\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rank and area of two-cycles in flat tori},
  pdfauthor={Kachon Ng},
  pdfsubject={Systolic inequalities and random flat tori},
  pdfkeywords={Systolic inequalities, flat tori, integral two-cycles,
    cup-product rank, random lattices, geometry of numbers, isometric involutions}}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}
\newcommand{\T}{\mathbb T}
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Mass}{\mathbf M}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\spt}{\operatorname{spt}}
\newcommand{\syst}{\operatorname{syst}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\textit{#2}}}

\begin{document}

\title{Rank and area of two-cycles in flat tori}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}
\date{}

\begin{abstract}
We address three questions of Gromov on two-cycles in flat tori.
If a class induces a cup pairing of rank $2r>0$ on real first
cohomology, every integral representative has area at least
$cr\lambda^2/\log(2r)$, where $\lambda$ is the systole.
Suitable Abel--Jacobi curves attain this order.
On a Haar random flat $n$-torus of volume one, the infimal area
at rank $2r$ has mean of order $nr$. For the infimum over genus-$k$
maps, the maximum relative error from $nr/(2\pi e)$ over
$1\le r\le k\le n/2$ tends to zero in $L^1$.
For unrestricted genus this holds over $1\le r\le R$ if $R=o(n)$.
Even with trace $-(2r+2)$ on real first homology, an isometric
involution can preserve cycles of area $\asymp r\lambda^2/\log(2r)$.
Let $q$ be the mod-two cup-product rank on reductions of anti-invariant
integral one-classes. For $q>0$, every invariant representative
has area at least $\pi(q+2)\lambda^2/16$ and meets at least $q+2$
fixed components. This count is sharp.
\end{abstract}

\maketitle

\section{Introduction}

How much area is needed to represent a two-class of large rank in
a flat torus? On $\R^n/\Z^n$ the least area at rank $2r$ is $r$
\cite[\S 2.D.1, pp.~308--309]{Gr}. Among all flat tori of systole
one, we show that the smallest possible order is $r/\log(2r)$.
For a random torus of volume one in dimension $2g$, the mean
infimal area at rank $2r$ has order $gr$. If the source has genus
$g$, we determine its asymptotic value, $gr/(\pi e)$, uniformly
over all $1\le r\le g$.

These estimates concern two questions from Gromov's
\emph{Systoles and intersystolic inequalities} \cite{Gr}, on the
dependence on rank (\S 3.C.3) and the mean values of two area
functions (\S 2.E). A third question (\S 3.C.5) asks when an involution
removes the logarithmic loss. We give counterexamples to the
suggested trace condition alone and a sufficient condition in
terms of integral cohomology.

Let $T=T_\Lambda=\R^n/\Lambda$, where $\Lambda$ is a lattice of
full rank. Its first minimum $\lambda=\lambda_1(\Lambda)$ is the
length of a shortest noncontractible loop in $T$. A class
$0\ne z\in H_2(T;\Z)$ defines an alternating form
\[
 B_z(u,v)=\pair{u\smile v}{z},\qquad u,v\in H^1(T;\R).
\]
The \emph{degree-one rank} of $z$ is $2r=\rank B_z$.
Write $\A(z)$ for its infimal area over integral Lipschitz
cycles, counted with multiplicity.

Following \cite[\S\S 2.D--2.D.2, pp.~307--309]{Gr}, put
\begin{align*}
 s_{2r}(T)&=\inf_{\rank B_z=2r}\A(z),\\
 s_{2r,k}(T)&=\inf\{\area(f): f\colon\Sigma_k\to T
       \text{ smooth},\ \rank B_{f_*[\Sigma_k]}=2r\}.
\end{align*}
Here $\Sigma_k$ is a closed connected oriented surface of genus $k$.
Both infima prescribe \emph{exact} rank. We take
$1\le r\le\lfloor n/2\rfloor$ and $k\ge r$, the latter necessary
by pullback to $H^1(\Sigma_k;\R)$. All comparison constants are
absolute unless indicated otherwise, and $\log$ is natural.

\subsection{Rank and height}
Our first result is uniform in the ambient dimension and imposes
no restriction on the genus of a representative.

\begin{mainthm}\label{thm:rank}
On every flat torus,
\begin{equation}\label{eq:rank}
 s_{2r}(T)\ \ge\ c\,\frac{r}{\log(2r)}\,\lambda^2 .
\end{equation}
For every $r\ge1$ there are flat $2r$-tori on which
$s_{2r,r}(T)\le C r\lambda^2/\log(2r)$.
\end{mainthm}

The sharp examples follow from the Jacobians of Buser and Sarnak
\cite{BS} and the area of the Abel--Jacobi curve
\cite[\S 2.D.3]{Gr}. The point of \eqref{eq:rank} is the lower
bound for arbitrary integral classes. At genus $r$, Gromov's
surface estimate \cite[\S 2.D.4, p.~311, $(**)$]{Gr} uses the
homological one-systole of a general target. On a flat torus
this equals $\lambda$, giving
$s_{2r,r}\ge cr\lambda^2/\log^2(r+1)$.\footnote{In
Remark~(b) on p.~319 of \cite{Gr} the logarithmic square appears
as a multiplier of $g^2$. Substitution of $\lambda\asymp\sqrt g$
into $(**)$ on p.~311 places it in the denominator.}
Theorem~\ref{thm:rank} saves one logarithm on flat tori and
applies to the smaller infimum $s_{2r}$.

To compare with \S 3.C.3 of \cite{Gr}, let $z$ be an integral
$d$-class, $d\ge2$, nonzero over the chosen field, in a
Riemannian manifold $W$ with $\pi_2(W)=\cdots=\pi_d(W)=0$.
On pp.~327--328 Gromov gives inequalities (2) and (3) of the form
\[
 \syst\pi_1(W)\le C_d\,t^{-1/d}
       \exp(C'_d\sqrt{\log t})\,(\vol z)^{1/d}.
\]
Here $\vol z$ is the infimal volume of representatives. The
parameter $t$ is the simplicial height $h$ in (2) and the rank
$b$ of the pairing on \emph{total} cohomology in (3). The latter
pairing evaluates cup products on $z$ and is zero on pairs of
degrees that do not sum to $d$. On p.~328 Gromov asks whether
(2) or (3) can be \textquotedblleft brought to the shape of
(1)\textquotedblright, with a logarithm in place of the exponential.
He also asks for an analogue for the modified height $h_+$.
He singles out (1) and (3) for two-classes on flat tori.

For our classes the total rank over $\R$ is
\begin{equation}\label{eq:total}
 b=b(z)=2r+2
\end{equation}
by the two additional blocks of degrees $(0,2)$ and $(2,0)$.
The heights defined in \S\ref{sec:classes} satisfy $h_+(z)=2r$
and $h(z)\asymp r$ (Lemma~\ref{lem:height}).

For $t=h,b$, Theorem~\ref{thm:rank} replaces the exponential
in (2) and (3) by $\sqrt{\log t}$, improving on the proposed
$\log t$ factor. The same bound holds for $h_+$. Thus
\begin{equation}\label{eq:heights}
 \lambda\le C\sqrt{\frac{\log t}{t}}\,\A(z)^{1/2},
 \qquad t\in\{b(z),h(z),h_+(z)\}.
\end{equation}
The square root of the logarithm in this length bound is optimal.
The real simplicial seminorm used in Gromov's (1) vanishes here,
since multiplication by an integer $m>1$ acts by $m^2$ on
$H_2(T;\R)$ and cannot increase that seminorm. The conclusions
in \eqref{eq:heights} concern integral two-classes on flat tori.
The proof uses the Euclidean periods of the target and does not
treat general manifolds or higher-dimensional classes.

\subsection{Averages}
Gromov asks how the two area functions behave on the space of
flat tori and, in particular, \textquotedblleft What are the
average values of these functions?\textquotedblright\
\cite[\S 2.E, p.~320]{Gr}. In his normalization
\cite[pp.~315--316]{Gr}, $n=2g$ and the volume is one.
The rank index on p.~320 is our $2r$. The two functions displayed
there thus read $\syst_2^{2r}=s_{2r}$ and
$\syst_2^{2r,g}=s_{2r,g}$. We allow any admissible genus $k$ and
both even and odd ambient dimensions.

We use Haar probability on $X_n=\SL_n(\R)/\SL_n(\Z)$, as
suggested by \cite[\S 2.D.5, p.~312]{Gr}. Since the area
functions are invariant under orthogonal changes of coordinates,
this amounts to using the induced probability on isometry classes
of tori. Put $\nu_n=n/(2\pi e)$ and write
\[
 D_r=\left|\frac{s_{2r}}{r\nu_n}-1\right|,\qquad
 D_{r,k}=\left|\frac{s_{2r,k}}{r\nu_n}-1\right|.
\]

\begin{mainthm}\label{thm:random}
For $\Lambda$ distributed according to Haar probability on $X_n$,
\[
 \E s_{2r}(T_\Lambda)\asymp \E s_{2r,k}(T_\Lambda)\asymp nr .
\]
With probability at least $1-Ce^{-cn}$, simultaneously for
$1\le r\le\lfloor n/2\rfloor$ and $k\ge r$,
\begin{equation}\label{eq:typical}
 c nr\le s_{2r}(T_\Lambda)\le s_{2r,k}(T_\Lambda)\le C nr .
\end{equation}
The expected maximal relative errors satisfy
\begin{align}
 \E\!\sup_{\substack{1\le r\le R\\ k\ge r}}
 \max\{D_r,D_{r,k}\}
 &\le C\,\frac{R}{n}\log\frac{en}{R}
 \qquad (1\le R\le\lfloor n/2\rfloor),\label{eq:uniform}\\
 \E\!\max_{1\le r\le\lfloor n/2\rfloor}D_{r,r}
 &\le C\,\frac{\log n}{n},\label{eq:minimal}\\
 \E\!\max_{1\le r\le k\le\lfloor n/2\rfloor} D_{r,k}
 &\le \frac{C}{\log n}.\label{eq:prescribed}
\end{align}
\end{mainthm}

In Gromov's dimension $n=2g$, \eqref{eq:prescribed} gives
\begin{equation}\label{eq:gromovmean}
 \E s_{2r,g}\sim\frac{gr}{\pi e}\qquad
   \text{uniformly for }1\le r\le g\text{ as }g\to\infty .
\end{equation}
For the unrestricted function we obtain the same equivalent
for $r=o(g)$ by \eqref{eq:uniform} and the order $gr$ at every
rank. In particular, at full rank,
\[
 \E s_{2g}\asymp g^2,\qquad
 \E s_{2g,g}\sim\frac{g^2}{\pi e}.
\]
When $\lambda\asymp\sqrt g$, Gromov records
$s_{2g}\ge c_\varepsilon g^{2-\varepsilon}$
\cite[p.~320]{Gr}. Theorem~\ref{thm:rank} gives
$c g^2/\log(2g)$ under that hypothesis alone.

At fixed rank the leading lower bound in probability follows from
known sublattice estimates \cite[p.~876, Remark 3]{SW}. As explained
in \S\ref{sec:comparison}, a direct first moment reaches
$r=o(n/\log n)$. Counting only planes compatible with small area
gives \eqref{eq:uniform} throughout $r=o(n)$, uniformly over
all genera $k\ge r$. The independent-period argument for minimal
genus gives the faster rate \eqref{eq:minimal}. The estimate
\eqref{eq:prescribed} requires us to count the possible relations
between periods when $k>r$. The rate in \eqref{eq:prescribed}
uses the Gaussian estimate of Letwin, Reis and Rothvoss \cite{LRR}.
For \eqref{eq:gromovmean} alone, our argument can also use the
earlier reverse Minkowski theorem of Regev and Stephens-Davidowitz
\cite{RS}, as explained in \S\ref{sec:gaussian}.

At rank two we obtain a second term. By
Theorem~\ref{thm:ranktwo} in Appendix~\ref{sec:ranktwo},
\[
 \E s_2=\E s_{2,g}
 =\frac{g}{\pi e}-\frac{\log(2g)}{4\pi e}+O(1).
\]
In particular the order of the error in \eqref{eq:minimal} is sharp.

Thus we answer the average-value question asymptotically for
the prescribed genus in \S 2.E. For unrestricted genus the
leading constant at proportional rank remains open. We obtain
no general formula for exact means in fixed dimension. The
question on real mass and eigenvalues in the next paragraph of
\cite[p.~320]{Gr} is separate.

\subsection{Symmetry}
Let $I$ be an isometric involution of $T$ fixing $z$ in homology.
Write $\A_I(z)$ for the infimum of areas over integral Lipschitz
cycles $c$ in $z$ satisfying $I_\#c=c$. In \S 3.C.5 of
\cite[p.~329]{Gr}, motivated by hyperelliptic surfaces, Gromov
proposes a bound under additional homological hypotheses. For
two-classes it reads
\begin{equation}\label{eq:proposal}
 \lambda\le C b^{-1/2}\A_I(z)^{1/2}.
\end{equation}
In the parenthesis following this conjecture Gromov suggests
$\tr I_*\approx-b$ on the \emph{ambient} $H_1(T;\R)$ as a
\textquotedblleft suitable homological condition\textquotedblright.
Even equality alone does not imply
\eqref{eq:proposal}.

\begin{mainthm}\label{thm:trace}
There are flat tori with isometric involutions and primitive integral
two-classes of arbitrarily large total rank $b$ such that
\[
 \tr(I_*|H_1(T;\R))=-b,\qquad
 \frac{b\lambda^2}{\A_I(z)}\asymp\log b .
\]
The invariant area is attained by cycles with connected support.
One can require $I=-1$ on $T$, or, in a second family, that the
degree-one rank be the same over every field.
\end{mainthm}

Thus the loss in \eqref{eq:proposal} can be of order
$\sqrt{\log b}$. To detect fixed points, put
\[
 L^-=\ker(1+I^*\colon H^1(T;\Z)\to H^1(T;\Z)),\qquad
 U=\im(L^-\longrightarrow H^1(T;\F)).
\]
Let $q=q_I(z)$ be the rank on $U$ of the pairing evaluated on
the reduction of $z$ modulo two. We take the anti-invariant
sublattice \emph{before} reducing the coefficients. In the two
families of Theorem~\ref{thm:trace} we have $q=2$ and $q=0$,
respectively. The first loses rank on reduction modulo two and the
second on restriction to $U$.

\begin{mainthm}\label{thm:fixed}
For every nonzero integral two-class admitting an invariant
representative,
\begin{equation}\label{eq:fixed}
 \A_I(z)\ \ge\ \frac{\pi}{16}\max\{4,q+2\}\,\lambda^2 .
\end{equation}
If $q>0$, the support of every invariant closed integral
two-current representing $z$ meets at least $q+2$ components of
$\Fix I$. This count is sharp for every positive even $q$.
\end{mainthm}

Thus $q+2\ge\eta b$ implies \eqref{eq:proposal} with a constant
depending only on $\eta>0$. For inversion this applies whenever
the degree-one rank is unchanged modulo two.
More generally, under the same rank preservation and the exact
trace condition, the optimal order of $\A_I(z)/\lambda^2$ at
fixed $b,n$ is $b/\log b+(2b-n)_+$, where $x_+=\max\{x,0\}$
(Corollary~\ref{cor:dimension}). This explains the role of the
ambient dimension in the second example.

\subsection{Methods}
An area bound gives a graph with short vector labels
whose sums around cycles span at least $2r$ independent lattice
directions (\S\ref{sec:graph}). We pass to a subgraph on which the
period map is injective on cycles. With labels of norm at most $B$,
a cycle of $O(\log(2r))$ edges gives a nonzero period of norm
$O(B\log(2r))$. A nonbacktracking walk finds one of norm
$O(B\sqrt{\log(2r)})$ (\S\ref{sec:walk}). Squaring saves a logarithm
in the area bound. This shortening of graph periods is analogous
to the shortening Gromov discusses for curves in Jacobians
\cite[p.~315]{Gr}.

For the random problem, the independent periods lie in a small
ellipsoid in a space of matrices. Counting lattice frames gives
the order of the means at every rank (\S\ref{sec:random}).
For the leading term at sublinear rank, calibration reduces the
problem to covolumes in rational planes. We count only planes
that can occur inside the span of the graph periods and apply the
frame mean value formula again (\S\ref{sec:small}).

For prescribed genus we transfer an energy bound to a finite
list of conformal structures (\S\ref{sec:minimal}). In minimal
genus the period columns are independent. In larger genus their
relations lead to a sum over sublattices of the integral first
cohomology. We prove a uniform estimate for this sum
(\S\ref{sec:heightcount}) and use symplectic duality to control
short directions in the Hodge metric (\S\ref{sec:prescribed}).

Jacobians give the examples in \S\ref{sec:examples}.
In \S\ref{sec:fixed} maps of odd degree to two-tori detect fixed
components on the support of an invariant current.

\section{From two-cycles to periods}\label{sec:graph}

\subsection{Integral classes}\label{sec:classes}
Identify $H_1(T;\Z)$ with $\Lambda$, $H^1(T;\Z)$ with the dual
lattice $\Lambda^*$ and $H_2(T;\Z)$ with $\bigwedge^2\Lambda$.
The latter identification takes $u\wedge v$ to the class of the map
\[
 (s,t)\longmapsto su+tv\bmod\Lambda,\qquad (s,t)\in\R^2/\Z^2 .
\]
The integral normal form of an alternating matrix gives
\begin{equation}\label{eq:normal}
 z=\sum_{i=1}^r u_i\wedge v_i
\end{equation}
with $2r$ linearly independent lattice vectors, the elementary
divisors being absorbed into the $u_i$. See also
\cite[Propositions 3.5--3.6 and Theorem A]{BKM} for the torus
decomposition and the minimal genus.

In the notation of \cite[\S 3.C.3, p.~327]{Gr}, $h(z)$ is the least
number of simplices of all dimensions in a triangulated polyhedron $P$ admitting a
map $f\colon P\to T$ with $z\in f_*H_2(P;\Z)$. The modified height
$h_+(z)$ is the least $\ell^1$-norm of an integral singular cycle
representing $z$.

\begin{lemma}\label{lem:height}
For every nonzero integral two-class,
\[
 h_+(z)=2r,\qquad 2r+2\le h(z)\le 54r .
\]
\end{lemma}

\begin{proof}
By naturality the total pairing factors through $H^*(P;\R)$.
Its rank \eqref{eq:total} is at most the total number of
simplices of $P$. For the
upper bound, take the wedge of the $r$ tori in \eqref{eq:normal}.
A periodic $3$ by $3$ square grid with parallel diagonals triangulates
each torus with $9+27+18=54$ simplices.

Choose singular cocycles representing a basis of $H^1(T;\R)$ and
write $a(e)$ for the column of their values on an edge $e$. For a
cycle $\sum_\sigma m_\sigma\sigma$ representing $z$, the Alexander--Whitney
formula for the cup product gives the matrix
\[
 [B_z]=\sum_\sigma m_\sigma
             a(\sigma_{01})a(\sigma_{12})^{\mathsf T}.
\]
Each term has rank at most one. Thus $2r$ is bounded by the number
of nonzero terms, hence by $\sum_\sigma |m_\sigma|$.
For the reverse inequality project the affine triangles
\[
 [0,u,u+v]-[0,v,u+v]
\]
to $T$. They have the same boundary there, and their difference
represents $u\wedge v$. Now use \eqref{eq:normal}.
\end{proof}

\subsection{Area and genus}
For a finite Lipschitz chain $c$ we put
\[
 \area(c)=\sum_\sigma |m_\sigma|\int_{\Delta^2}J_2 D\sigma,
 \qquad c=\sum_\sigma m_\sigma\sigma ,
\]
where like simplices have been combined. For a surface map we
integrate the same Jacobian over the source.
Denote by $\lambda_j(\Lambda)$ the least radius
of a closed ball centered at zero containing $j$ linearly independent
lattice vectors.

\begin{lemma}\label{lem:upper}
One has
\[
 s_{2r}=\inf_{k\ge r}s_{2r,k},\qquad
 s_{2r}\le s_{2r,k}\le s_{2r,r}\le r\lambda_{2r}^2\le r\lambda_n^2 .
\]
Both area functions are continuous on $X_n$.
\end{lemma}

\begin{proof}
An ordered smooth triangulation of the source gives
$s_{2r}\le s_{2r,k}$. Conversely, separate the multiplicities of a
Lipschitz cycle into signed triangles. Pair equally parametrized edges
with opposite boundary signs, then split each vertex according to
the circles in its link. The resulting oriented surfaces carry a
map of the same total area and class. In particular the metric
obtained by gluing equilateral triangles is locally bi-Lipschitz to
a smooth surface metric, including at the finitely many cone points.
The maps admit smooth approximations converging uniformly and in
$W^{1,2}$, by smoothing in an ambient Euclidean space and projecting
from a tubular neighborhood of $T$. Uniform closeness preserves the
class, and strong $L^2$ convergence of derivatives gives convergence
of areas by $|J_2 A-J_2 B|\le(\|A\|+\|B\|)\|A-B\|$ for the
Hilbert--Schmidt norm in local Euclidean coordinates.

Translate the maps of the components so that chosen points map to
zero. In a coordinate disk about each such point precompose with
$x\mapsto\chi(|x|)x$, where $\chi$ is smooth, nondecreasing, zero
near the center and one near the boundary. This degree-one collapse
has nonnegative Jacobian $\chi(\chi+|x|\chi')$, so the area is
unchanged by change of variables. Join the components by tubes
mapped to zero, using disks inside the constant regions. Additional
handles can be attached in the same way. This proves the first
identity and shows that $s_{2r,k}$ is nonincreasing in $k$.

Pair $2r$ independent vectors of length at most $\lambda_{2r}$.
The resulting $r$ torus maps have total area at most
$r\lambda_{2r}^2$ and together give rank $2r$. The preceding
construction works for every $k\ge r$. Finally a linear isomorphism
$D$ taking one lattice to another preserves rank and increases areas
by at most the factor $\|\bigwedge^2 D\|$. Applying this to $D$
and $D^{-1}$ as $D$ tends to the identity proves continuity.
\end{proof}

\subsection{Mass on small balls}
We shall use integral currents to obtain a small cover of a
representative. Regard a covector on $\R^n$ as a parallel one-form
on $T$. Say that a closed integral two-current $Z$ represents $z$ if
\begin{equation}\label{eq:pairing}
 Z(\alpha\wedge\beta)=B_z(\alpha,\beta)
 \quad\text{for all parallel one-forms }\alpha,\beta .
\end{equation}
These periods determine $z$, since the products of integral coordinate
classes form a basis of $H^2(T;\Z)$. Integration over a Lipschitz
cycle gives such a current, with mass at most the area of the cycle.
Indeed, Lipschitz pushforward commutes with boundary. To verify
\eqref{eq:pairing}, straighten each lifted simplex to the affine
simplex on its vertices. The straight-line homotopies project
compatibly on faces, so Stokes' theorem preserves the integrals of
closed forms. On the straightened cycle the assertion is the usual
de Rham pairing.

For $\A_I$ we have required equality under pushforward of chains,
so the corresponding currents are invariant. The lower bounds
also hold with the infimum taken over all invariant integral
currents representing $z$. We use only that the minimum mass in this larger family is at
most $\A_I(z)$. An empty infimum is $+\infty$.

\begin{lemma}\label{lem:mass}
There is a mass minimizer $Z$ among the closed integral currents
representing $z$. The same holds with the constraint $I_\#Z=Z$
whenever this family is nonempty. In either case, with $K=\spt Z$
and mass measure $\mu=\|Z\|$,
\begin{equation}\label{eq:density}
 \mu(B(x,s))\ge\pi s^2\qquad (x\in K,\ 0<s<\lambda/2).
\end{equation}
\end{lemma}

\begin{proof}
Existence follows from compactness and lower semicontinuity of
mass \cite{FF,Si}. Apply the local Federer--Fleming theorem
\cite[Ch.~6, Theorem 3.15]{Si} in finitely many flat charts.
Weak limits agree on overlaps, and a partition of unity gives
convergence on the torus. Both the finitely many period constraints
in \eqref{eq:pairing} and the optional invariance constraint are
closed under this convergence.

The rectifiable varifold associated to $Z$ is stationary. Indeed
the flow of a smooth field preserves the periods by Stokes' theorem.
As the flow is injective, the mass of the pushed current equals
that of the pushed varifold. Thus the first variation vanishes
for every admissible flow. In the invariant case the variation on
a field $X$ equals that on $(X+I_*X)/2$ by invariance and linearity.
The latter field generates a flow commuting with $I$.

Below the injectivity radius $\lambda/2$, Euclidean monotonicity
for stationary varifolds applies \cite[\S 5]{Al},
\cite[Ch.~4, (3.8)--(3.14)]{Si}. The density is a positive integer
at $\mu$-almost every point, yielding \eqref{eq:density} there.
Approximate any support point by these points, using slightly
smaller balls, to obtain \eqref{eq:density} everywhere on $K$.
\end{proof}

\subsection{The graph of a cover}
Give the oriented edges of a finite simple graph vector labels
$x_{ij}=-x_{ji}\in\R^n$. The \emph{period} of a cycle is the sum
of its labels with the corresponding coefficients. This defines a
linear period map on the real cycle space.

\begin{lemma}\label{lem:graph}
Let $A$ be the mass of a minimizer in Lemma~\ref{lem:mass} and
let $0<R<\lambda/10$. There is a graph on $N$ vertices with
\begin{equation}\label{eq:net}
 N\le\frac{4A}{\pi R^2},\qquad |x_{ij}|<4R ,
\end{equation}
whose integral cycles have periods in $\Lambda$. Let $P$ be the
real span of these periods. Its annihilator satisfies
$P^\circ\subseteq\rad B_z$. In particular $\dim P\ge 2r$.
One can retain a spanning forest and $r$ further edges so that
the period map on the resulting cycle space is injective.
\end{lemma}

\begin{proof}
Take a maximal $R$-separated set of centers on $K$. The disjoint
balls of radius $R/2$ give the bound on $N$ by \eqref{eq:density}.
Join centers when their open $2R$-balls $U_i,U_j$ meet.
There is a unique displacement $x_{ij}$ from $i$ to $j$ of
length less than $4R$, since $8R<\lambda$. Periods of integral
cycles belong to $\Lambda$ by telescoping modulo $\Lambda$.

If a covector $\alpha$ annihilates $P$, choose constants $c_i$
satisfying
$c_j-c_i=\alpha(x_{ij})$ on each edge. Indeed one can first
assign them on a spanning forest and then use the fundamental
cycles. Write $y_i(x)$ for the displacement of length less than
$2R$ from center $i$ to $x\in U_i$. On an overlap,
$y_i(x)-y_j(x)=x_{ij}$ by uniqueness. Hence the functions
$c_i+\alpha(y_i(x))$ glue to a primitive $f$ of $\alpha$ on
$\bigcup_i U_i$. Choose a smooth cutoff $\chi$ supported there
and equal to one near $K$. For any parallel one-form $\beta$,
\[
 B_z(\alpha,\beta)=Z(d(\chi f\beta))=0 .
\]
Thus $P^\circ\subseteq\rad B_z$, so $\dim P\ge 2r$.
Each edge outside the forest forms a unique cycle with edges of
the forest. These fundamental cycles form an integral basis of
the cycle lattice. Indeed, subtract from any cycle the fundamental
cycles with coefficients given by its chords. The remaining cycle
is supported on a forest and hence vanishes. Select $r$ fundamental
cycles with independent periods and keep only their chords and
the forest.
\end{proof}

\section{A short period}\label{sec:walk}

\subsection{Displacement on a graph}
A graph of minimum degree three has a cycle of logarithmic length.
We need to bound the norm of the sum of the labels on one such
cycle. The usual squared norm on a weighted flow lattice
\cite{Ba} is diagonal in edge coordinates. In our problem the
squared norm $\|\sum_e c_e x_e\|^2$ can have cross terms. The proof uses
the non-returning walk of the Moore bound \cite{AHL} and a
forward and backward martingale decomposition, in the spirit of
\cite[Lemma 4.3]{NPSS}. The directed-edge chain need not be
reversible. Reversal of the entire path, reversing each edge
as well, will suffice.

\begin{lemma}\label{lem:walk}
Let a nonempty simple graph on $m$ vertices have minimum degree
at least three. Suppose its oriented edges have antisymmetric labels
of norm at most $B$ in a real Hilbert space. Put
$L=\lceil\log_2(2m)\rceil$. There is a simple cycle of at most
$2L$ edges whose period has norm at most $14B\sqrt L$.
\end{lemma}

\begin{proof}
Start with a uniformly chosen oriented edge and at each step choose
uniformly among the edges that do not retrace the last one. A legal
path $v_0,\ldots,v_L$ has probability
\[
 \frac{1}{2|E|}\prod_{i=1}^{L-1}\frac{1}{\deg(v_i)-1},
\]
where $E$ is the undirected edge set. This gives the asserted
reversal symmetry. Put $Y_i=x_{v_{i-1}v_i}$ and
$S_j=Y_1+\cdots+Y_j$, with $S_0=0$.

At the visit to $v_i$, let $H_i$ be the mean of the outward
labels on the $\deg(v_i)-2$ edges other than the two used in
this visit. For $1\le i<L$ set
\[
 F_i=Y_{i+1}-H_i,\qquad G_i=Y_i+H_i .
\]
Given $v_0,\ldots,v_i$, the chosen label and the mean of the
remaining available labels have the same conditional expectation.
Thus the $F_i$ are martingale differences in the forward direction.
In reverse order the same argument applies to $-Y_i-H_i$,
since the unused edges are the same. Equivalently,
$\E[G_i\mid v_i,\ldots,v_L]=0$.

Both sequences are bounded in norm by $2B$. Orthogonality gives
a terminal second moment at most $4LB^2$ for each martingale.
By the maximal inequality applied to their squared norms, with
probability at least $1/2$ we have simultaneously
\[
 \max_{j<L}\left\|\sum_{i=1}^j F_i\right\|\le4B\sqrt L,
 \qquad
 \max_{1\le j<L}\left\|\sum_{i=j}^{L-1}G_i\right\|\le4B\sqrt L .
\]
This is automatic for $B=0$. On this event all prefix sums of
$G_i$ have norm at most $8B\sqrt L$. The identity
\[
 2S_j=Y_1+Y_j+\sum_{i=1}^{j-1}(F_i+G_i),\qquad 1\le j\le L,
\]
now gives $\max_{0\le j\le L}\|S_j\|\le 7B\sqrt L$.
Call a path satisfying this last bound good.

A first repeated vertex on a good path closes a simple cycle with
the required bound, since immediate returns are forbidden.
Otherwise every good path is simple. Some starting vertex has
conditional probability at least $1/2$ of a good path. Given this start, each
path has probability at most $1/(3\cdot 2^{L-1})$, so there are
at least $3\cdot 2^{L-2}>m$ good paths. Two end at the same vertex.
Follow them from their first divergence to the first vertex on
the first path that lies again on the second. The resulting simple cycle has period equal to the difference
of the two prefix sums at that vertex, even if their lengths
differ. Its norm is at most $14B\sqrt L$.
\end{proof}

\subsection{Proof of the lower bound in Theorem~\ref{thm:rank}}
Take a minimizing current representing $z$ and write $A$ for its
mass. Put $R=4\sqrt{A/r}$. If $\lambda\le10R$, the desired
bound follows at once. Otherwise Lemma~\ref{lem:graph} gives
$N\le r/(4\pi)$. Retain a forest and $r$ chords as in the lemma.
With $c_0$ components, including isolated vertices, this graph has
$e=N-c_0+r$ edges. In particular
\[
 e-2N=r-c_0-N\ge r-2N>0 .
\]
Removing a vertex of degree at most two and its incident edges
cannot decrease this difference. Thus a nonempty subgraph of
minimum degree at least three remains. Its period map is still
injective on cycles.

Apply Lemma~\ref{lem:walk} with $B=4R$ and $m\le N\le r$.
The simple cycle is nonzero in the integral cycle space, so its
period is a nonzero lattice vector. Consequently
\[
 \lambda\le56R\sqrt{\lceil\log_2(2r)\rceil}.
\]
As $A\le\A(z)$, this proves \eqref{eq:rank}, and
Lemma~\ref{lem:height} gives \eqref{eq:heights}.
We prove sharpness in \S\ref{sec:examples}.

The selection of a subgraph carrying prescribed homology is
related to the method of Balacheff, Parlier and Sabourau
\cite[Lemma 2.11 and proof of Theorem 7.2]{BPS}. Their Theorem 7.2
bounds the systolic area of a nontrivial finitely presentable
group with no infinite cyclic free factor in terms of its first
Betti number. Here the systole belongs to the target. At genus
$r$, a map whose image class has rank $2r$ is injective on real
first homology. At larger genus even a homologically nonzero
loop on the source can have zero period. This is why we select independent target periods
before applying the walk estimate.

\section{Random tori and independent periods}\label{sec:random}

Let $\omega_j$ be the volume of the unit $j$-ball and
$\rho_n=\omega_n^{-1/n}$. Then
\begin{equation}\label{eq:balls}
 \omega_j\le(2\pi e/j)^{j/2},\qquad
 \rho_n^2=\nu_n\bigl(1+O((\log n)/n)\bigr),
 \qquad \nu_n=\frac{n}{2\pi e}.
\end{equation}
The first bound follows by integrating a Gaussian and the second
by Stirling's formula. The elementary inclusion of a cube in the
unit ball gives $\rho_n\le\sqrt n/2$.

We use the independent-tuple mean value formula of Siegel
\cite{Sie} and Rogers \cite{Rog}. For a nonnegative Borel function $f$ of
an $n$ by $j$ matrix, $1\le j<n$,
\begin{equation}\label{eq:rogers}
 \E\!\!\sum_{\substack{W\in\Lambda^j\\ \rank W=j}} f(W)
   =\int_{\R^{n\times j}}f(W)\,dW .
\end{equation}
Here $\Lambda^j$ denotes ordered tuples of lattice columns.
Independence means linear independence over $\R$.
See \cite[Theorems 1--2]{Kim} for this formulation and
\cite[Theorem 1.1 and the corollary to Theorem 1.2]{KimA}
for a modern proof. Transposition converts the row convention to
ours, and monotone truncation gives the stated Borel version.
No primitivity condition or identification of opposite vectors
is imposed. Every application of \eqref{eq:rogers} uses fewer
than $n$ columns, even for classes of full rank.

\subsection{Ellipsoids of periods}
For a real matrix $X$ write $\|X\|_F$ for its Frobenius norm.
Orient the edges of a graph as in Lemma~\ref{lem:graph} and select
$j$ chords with independent fundamental periods, keeping the
spanning forest. Write $X$ for the matrix of edge labels and $C$
for the matrix whose columns are the fundamental cycles, oriented
to have coefficient $+1$ on their own chord. If the retained graph
has at most $\ell$ edges, pad $X$ with zero columns and $C$ with
zero rows up to $\ell$ edges.

\begin{lemma}\label{lem:ellipsoid}
The matrix $W=XC$ has $j$ independent columns in $\Lambda$.
Writing $G=C^{\mathsf T}C$, one has
\begin{equation}\label{eq:ellipsoid}
 C\in\{0,\pm1\}^{\ell\times j},\quad
 G\ge \mathrm{Id}_j,\quad
 \det G\le\binom{\ell}{j},\quad
 \|WG^{-1/2}\|_F\le4R\sqrt \ell .
\end{equation}
\end{lemma}

\begin{proof}
The chord rows of $C$ form the identity. Every maximal minor of
$C$ is $0$ or $\pm1$. Indeed, discard padding and restrict cycles
to any $j$ edges. If the complementary edges contain a cycle,
restriction has a kernel. Otherwise they form a spanning forest,
by their number. Arbitrary integer coefficients on the remaining
$j$ edges then extend uniquely to an integral cycle, so restriction
is unimodular. The determinant bound follows by Cauchy--Binet.
Finally $CG^{-1/2}$ has orthonormal columns, giving
$\|WG^{-1/2}\|_F\le\|X\|_F\le 4R\sqrt \ell$.
\end{proof}

Fix $a=1/256$ and take $R=a\sqrt n$ for the rest of this section.
By \eqref{eq:rogers} with $j=1$,
\[
 \Prob\{\lambda\le 10R\}\le(10a\sqrt{2\pi e})^n.
\]
For $1\le j\le n/2$ consider the event that an independent
lattice frame $W$ satisfies \eqref{eq:ellipsoid} with $\ell=2j$
for some admissible $C$. For each fixed admissible
$C$ the ellipsoid for $W$ has volume
\begin{equation}\label{eq:ellvolume}
 (\det G)^{n/2}\omega_{nj}(4R\sqrt{2j})^{nj}
       \le (16a\sqrt{\pi e})^{nj}.
\end{equation}
The determinant factor comes from right multiplication by
$G^{1/2}$ on each of the $n$ rows. There are at most
$3^{2j^2}\le 3^{nj}$ matrices to consider. By \eqref{eq:rogers}
and \eqref{eq:ellvolume} the probability is at most
$(48a\sqrt{\pi e})^{nj}$, with base less than one.
We have taken the union over a deterministic list, so the graph
may depend on the lattice.

Let $\mathcal G_n$ exclude the short-vector and frame events.
Since $10a\sqrt{2\pi e}<1/6$ and $48a\sqrt{\pi e}<5/9$,
\[
 \Prob(\mathcal G_n^c)\le6^{-n}+\frac{(5/9)^n}{1-(5/9)^n}
  \le\frac{1}{36}+\frac{25}{56}<\frac12 .
\]
In particular $\Prob(\mathcal G_n^c)\le Ce^{-cn}$.
On $\mathcal G_n$ we have $\lambda>10R$ and
\begin{equation}\label{eq:graphfailure}
 N\le j\le n/2\quad\Longrightarrow\quad
 \dim P<j
\end{equation}
for the period span $P$ of every graph of Lemma~\ref{lem:graph}
at this scale.
Indeed a forest and $j$ chords would use at most $2j$ edges.
If $s_{2r}<\pi R^2r/4$, take a current minimizing mass in a class
with area below this threshold. Lemma~\ref{lem:graph} gives
$N<r$, contradicting
\eqref{eq:graphfailure} with $j=r$. This proves the simultaneous
lower bound in \eqref{eq:typical}. Since $\Prob(\mathcal G_n)>1/2$,
it also gives $\E s_{2r}\ge(\pi a^2/8)nr$ in every dimension.

\subsection{The last successive minimum}
For the upper bound we need an estimate uniform in the dimension.
The power of the tail for fixed dimension also follows from
\cite[Proposition 3.2]{KS}.

\begin{lemma}\label{lem:last}
For $n\ge3$ and $t\ge1$,
\begin{equation}\label{eq:last}
 \Prob\{\lambda_n>t\rho_n\}\le C_0 n^2 t^{-n},\qquad
 \E\left(\lambda_n^2/\rho_n^2-1\right)_+
      \le C\,\frac{\log n}{n}.
\end{equation}
\end{lemma}

\begin{proof}
Set $V=t^n$ and sum the orthogonal projections onto the lattice
directions in the ball,
\[
 S=\sum_{\substack{v\in\Lambda\\ 0<|v|\le t\rho_n}}
       \frac{vv^{\mathsf T}}{|v|^2}.
\]
By \eqref{eq:rogers} and rotation invariance,
$\E S=(V/n)\mathrm{Id}_n$. In $\E\tr(S^2)$ the independent
ordered pairs contribute exactly $\tr((\E S)^2)$ by
\eqref{eq:rogers} with $j=2$. Each dependent pair contributes
one. Write it as $(av,bv)$ with $v\in\Lambda\setminus\{0\}$,
$a\ge1$ and $b\ne0$ integers. Taking all $v$ only overcounts.
There are at most $4m$ choices with $\max(a,|b|)=m$, and the
expected number of possible $v$ is $V/m^n$. Thus
\[
 \E\|S-\E S\|_F^2\le 4V\sum_{m\ge1}m^{1-n}\le C_0 V,
 \qquad C_0=4\zeta(2).
\]
If $\lambda_n>t\rho_n$, the matrix $S$ has a kernel and
$\|S-\E S\|_F\ge V/n$. This proves the probability bound.
Integrating it above $t_0=(C_0 n^2)^{1/n}$ gives
\[
 \E(\lambda_n^2/\rho_n^2-1)_+
 \le t_0^2-1+\frac{2t_0^2}{n-2}
 \le C\,\frac{\log n}{n}.\qedhere
\]
\end{proof}

For $n\ge3$, take $t=2$ in \eqref{eq:last} and use
Lemma~\ref{lem:upper} to obtain the simultaneous upper bound
in \eqref{eq:typical}. The expectation estimate in \eqref{eq:last}
gives the upper bound for the means. In dimension two both
functions are one by the degree bound and the construction in
Lemma~\ref{lem:upper} applied to a lattice basis. This proves
the order assertions in Theorem~\ref{thm:random}.

\section{The leading term at sublinear rank}\label{sec:small}

We now use all the independent periods of the graph. This step
restricts the rational planes that can carry a class of small
area. Write $\rho=\rho_n$ and, for a matrix $Y$ with independent
columns, let $v(Y)=\sqrt{\det(Y^{\mathsf T}Y)}$ be their Euclidean
volume.

\subsection{The plane of a class}
View $B_z$ as a map from $(\R^n)^*$ to $\R^n$ by contraction,
and denote its image by $E_z$. This $d$-plane, $d=2r$, is rational
with respect to $\Lambda$ by \eqref{eq:normal}. The proof of
Lemma~\ref{lem:graph} gives the inclusion
\begin{equation}\label{eq:plane}
 E_z\subseteq P ,
\end{equation}
where $P$ is the span of \emph{all} graph periods. Indeed
$P^\circ\subseteq\rad B_z=E_z^\circ$.
The next estimate is Gromov's full-rank mass argument
\cite[\S 2.E, pp.~316--318]{Gr} on the plane $E_z$.
Gromov also points to Lawson's work \cite{Law} on stable
homology of flat tori.

\begin{lemma}\label{lem:calib}
If $Y$ is a basis matrix of $\Lambda\cap E_z$, then every integral
current representing $z$ has mass at least $r\,v(Y)^{1/r}$.
\end{lemma}

\begin{proof}
In an orthonormal basis write the bivector of $z$ as
$\sum_{i=1}^r\mu_i e_{2i-1}\wedge e_{2i}$ with $\mu_i>0$.
The two-form $\sum_i e_{2i-1}^*\wedge e_{2i}^*$ has comass one,
so the mass is at least $\sum_i\mu_i$. By \eqref{eq:normal},
$z^{\wedge r}/r!$ is the wedge of $d$ independent lattice
vectors in $E_z$, so its norm is $\prod_i\mu_i\ge v(Y)$.
The result follows by the arithmetic-geometric mean inequality.
\end{proof}

\subsection{Why the graph is needed}\label{sec:comparison}
Let $\Delta_d$ denote the least covolume of a rank-$d$ sublattice
of $\Lambda$. Lemma~\ref{lem:calib} gives $s_{2r}\ge r\Delta_d^{1/r}$
with $d=2r$. For $d=2$ a flat subtorus gives equality. For fixed
$d$, Shapira and Weiss \cite[p.~876, Remark 3]{SW} report
Str\"ombergsson's asymptotic $\Delta_d^{1/d}=\sqrt{\nu_n}+o(1)$
in probability. At $d=n$, however, $\Delta_n=1$ identically.

One can see the intermediate limitation from the mean value formula
of Thunder \cite{Th}, in the form of \cite[Theorem 3 and the
following Remark (i)]{Kim}.
For $d<n$ the mean number of primitive rank-$d$ sublattices of
covolume at most $u\rho^d$ is $a(n,d)\omega_n^{-d}u^n$, where
\[
 a(n,d)=\frac{1}{n}\binom nd
 \prod_{i=1}^d
 \frac{\omega_{n-i+1}\zeta(i)}{\omega_i\zeta(n-i+1)}
\]
with $\zeta(1)$ interpreted as one in this formula.
As $n\to\infty$, uniformly for $2\le d\le n/2$,
\[
 \log\big(a(n,d)\omega_n^{-d}\big)\asymp d^2\log n .
\]
Indeed $\log(\omega_{n-i+1}/\omega_n)=\tfrac{i-1}{2}\log n+O(i)$
and $-\log\omega_i=\tfrac i2\log i+O(i)$ by Stirling's formula.
Thus for $0<\delta<1$ the direct first moment gives
\[
 \Prob\{s_{2r}<(1-\delta)r\rho^2\}
 \le a(n,d)\omega_n^{-d}(1-\delta)^{nr}.
\]
This gives the leading lower bound when $d=o(n/\log n)$.
For $d\asymp n/\log n$ the right side diverges whenever
$\delta=o(1)$. To reach $d=o(n)$ we use \eqref{eq:plane} to
restrict the count to planes compatible with a small-area cycle.

\subsection{Frames of small volume}
The following estimate will be used first for a basis of graph
periods over $\R$ and then for an integral basis of the lattice
in $E_z$.

\begin{lemma}\label{lem:volume}
Let $1\le m<n$, let $H$ be a positive definite $m$ by $m$
matrix, and put $D=\sqrt{\det H}$. The set of matrices
$Y\in\R^{n\times m}$ satisfying
\[
 \|YH^{-1/2}\|_F\le L\rho\sqrt m,\qquad v(Y/\rho)\le u
\]
has Lebesgue volume at most
\begin{equation}\label{eq:volbound}
 D^m u^{n-m}\exp\!\big(C_L m^2\log(en/m)\big)
 \qquad (L,u>0).
\end{equation}
\end{lemma}

\begin{proof}
Put $Y=\rho U H^{1/2}$. The Jacobian is $\rho^{nm}D^n$, and
$v(Y/\rho)=D v(U)$. Away from the null set of deficient frames
the indicator of the volume constraint is at most
$(u/(D v(U)))^{n-m}$. After removing $D^m u^{n-m}$, we obtain
the upper bound
\begin{align*}
 &\omega_n^{-m} e^{L^2m^2}
 \int_{\R^{n\times m}}e^{-m\|U\|_F^2}v(U)^{m-n}\,dU\\
 &\qquad =
 e^{L^2m^2}m^{-m^2/2}
 \prod_{i=1}^m
 \frac{\Gamma(n/2+1)\Gamma((m-i+1)/2)}
      {\Gamma((n-i+1)/2)} .
\end{align*}
For the equality, factor $v(U)$ into the successive orthogonal
lengths in Gram--Schmidt and integrate the columns in reverse order.
For column $i$ the perpendicular space has dimension $n-i+1$.
The radial power there is $m-i$, while the parallel part gives
an ordinary Gaussian integral in dimension $i-1$.

By the gamma recursion and log-convexity,
$\Gamma(n/2+1)/\Gamma((n-i+1)/2)\le(n+1)^{(i+1)/2}$.
Also $\Gamma(\ell/2)\le C m^{\ell/2}$ for $1\le \ell\le m$.
Thus the last display is bounded by
$e^{C_L m^2}n^m(n/m)^{m(m-1)/4}$. Since
$m\log(en/m)\ge\log(en)$, this proves \eqref{eq:volbound}.
\end{proof}

\subsection{Controlling the span of the periods}
Fix $M=a^{-2}$, where $a=1/256$ as in \S\ref{sec:random}.
Suppose $4Mr\le n$ and $\A(z)<r\rho^2$. On $\mathcal G_n$
take the graph of Lemma~\ref{lem:graph} at scale $a\sqrt n$.
Then $N<Mr$ by \eqref{eq:net} and $\rho\le\sqrt n/2$.
Apply \eqref{eq:graphfailure} at the test index $j_0=Mr$.
Together with \eqref{eq:plane} this shows that the dimension $j$
of the full period span satisfies
\begin{equation}\label{eq:window}
 d=2r\le j<Mr .
\end{equation}
Choose $j$ independent fundamental periods and pad the cycle matrix
to $\ell=(M+1)j$ rows. Lemma~\ref{lem:ellipsoid} gives
\begin{equation}\label{eq:span}
 \mathrm{Id}_j\le G,\qquad \sqrt{\det G}\le e^{C_1j},
 \qquad \|WG^{-1/2}\|_F\le L\rho\sqrt j
\end{equation}
for absolute $C_1,L$. The matrices $G$ for fixed $j$ lie in a
deterministic list of size at most $3^{(M+1)j^2}$.

\begin{lemma}\label{lem:index}
Outside an event of probability at most $Ce^{-cn}$, every
independent lattice frame $W$ satisfying \eqref{eq:span} for a
listed $G$, simultaneously for $1\le j\le n/4$, satisfies
\begin{equation}\label{eq:index}
 v(W/\rho)\ge e^{-C_2j},\qquad
 [\Lambda\cap\operatorname{span} W:W\Z^j]\le e^{C_2j}.
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:volume} with $m=j$, $H=G$ and $u=e^{-C_2j}$.
By \eqref{eq:rogers} and the size of the list, the probability of
a volume violation at $j$ is at most
\[
 \exp\!\big(Cj^2\log(en/j)-C_2 j(n-j)\big).
\]
Since $j\log(en/j)\le n$ and $j\le n/4$, the sum is exponentially
small for large absolute $C_2$.

For the index, write $W=VD$ with $V$ a basis of
$\Lambda\cap\operatorname{span} W$. Replacing $(V,D)$ by
$(VT^{-1},TD)$ for a unimodular $T$ puts the integer matrix $D$
in row Hermite normal form. For index
$s=|\det D|$ there are at most $s^{2j}$ possibilities. Indeed
there are at most $s^j$ choices of diagonal with product $s$, and
reduction in each column gives at most $s^j$ choices in total
for the remaining entries. For fixed $D$ count all independent
lattice frames $V$, dropping the basis requirement.
The ellipsoid in \eqref{eq:span} has volume at most
\[
 (\det G)^{n/2}\omega_{nj}(L\rho\sqrt j)^{nj}\le e^{Cnj}
\]
in the $W$ variables. In the $V$ variables its volume is $s^{-n}$
times as large. Sum over $G$ and apply \eqref{eq:rogers} to bound
the probability of an index $s>e^{C_2j}$ by
\[
 e^{Cnj}\sum_{s>e^{C_2j}}s^{2j-n}
 \le 2e^{Cnj-C_2jn/4}
\]
for $n\ge8$, since $\sum_{s\ge1}s^{-n/4}\le2$. Increase $C_2$
and sum over $j$. The finitely many smaller dimensions can be
absorbed in the probability constant.
\end{proof}

\subsection{Counting planes inside the span}
The next count has logarithm $O(j^2)$. The key is to count a
lattice by a coordinate projection of maximal covolume, which
bounds all slopes of the corresponding graph.

\begin{lemma}\label{lem:enumerate}
Let $d\le j$, and let $W,G$ satisfy \eqref{eq:span}
and \eqref{eq:index}. For each $\Lambda$-rational $d$-plane
$E\subseteq\operatorname{span}W$ with
$\operatorname{covol}(\Lambda\cap E)\le \rho^d$, there is a
basis $Y=WB$ of $\Lambda\cap E$ with $B$ in a list of at most
$e^{Cj^2}$ rational matrices depending only on $j,d$ and the
absolute constants. With $H=B^{\mathsf T}G B$ one has
\begin{equation}\label{eq:smallframe}
 \sqrt{\det H}\le e^{Cj},\qquad
 \|YH^{-1/2}\|_F\le L\rho\sqrt j .
\end{equation}
\end{lemma}

\begin{proof}
Set $\mathcal L=\{x\in\R^j:Wx\in\Lambda\}$. This lattice contains
$\Z^j$ with index at most $e^{C_2j}$. Start with any basis
$Y_0$ of $\Lambda\cap E$. Write $Y_0=WB_0$ with $B_0$ rational,
since its columns belong to $\mathcal L$. Put
$U=WG^{-1/2}/\rho$. By \eqref{eq:span} and \eqref{eq:index},
$\|U\|_F\le L\sqrt j$ and $v(U)\ge e^{-Cj}$. By the arithmetic-geometric mean inequality the product of the
largest $j-d$ singular values of $U$ is at most
\[
 (L\sqrt{j/(j-d)})^{j-d}\le e^{Cj}
\]
if $j>d$, using $s\log(j/s)\le j/e$ for $s=j-d$.
The empty product is one. Thus the Jacobian of
$U$ on every $d$-plane is at least $e^{-Cj}$. Applying this to
$Y_0/\rho=U G^{1/2}B_0$ and using $G\ge\mathrm{Id}_j$ gives
\begin{equation}\label{eq:coordinates}
 v(B_0)\le v(G^{1/2}B_0)\le e^{Cj}v(Y_0/\rho)\le e^{Cj}.
\end{equation}

Set $P_0=\Z^j\cap\operatorname{span} B_0$. As
$B_0\Z^d=\mathcal L\cap\operatorname{span} B_0$, the quotient
$(B_0\Z^d)/P_0$ injects into $\mathcal L/\Z^j$. Thus
\[
 \operatorname{covol}P_0=[B_0\Z^d:P_0]v(B_0)\le e^{Cj}.
\] We count the possible $P_0$.
Choose $d$ coordinates on which an integral basis matrix for
$P_0$ has a maximal absolute minor $D$. Then
$1\le D\le e^{Cj}$. The projection $Q\subseteq\Z^d$ has index
$D$, hence at most $D^{2d}$ possibilities by Hermite normal form.
Write $P_0$ as the graph of $j-d$ linear functionals on $Q$.
By Cramer's rule each coefficient has absolute value at most one.
Each row belongs to $Q^*$, which has just $D$ cosets modulo
$\Z^d$. Thus there are at most $3^d D$ choices per row.

Summing over $D$ and the coordinate sets gives at most $e^{Cj^2}$
possibilities. Superlattices of $P_0$ of index $s$ correspond by
duality in its span to sublattices of index $s$ in $P_0^*$.
Summing $s^{2d}$ up to $e^{C_2j}$ leaves the count at most
$e^{Cj^2}$ after increasing $C$. Choose a basis $B$ of each enumerated superlattice in advance.
For the one realized by $B_0$, we have $B=B_0T$ with $T$ unimodular
and $Y=WB=Y_0T$. The volumes in \eqref{eq:coordinates} are
unchanged, giving the determinant bound in
\eqref{eq:smallframe}. The norm bound follows because
$G^{1/2}BH^{-1/2}$ has orthonormal columns.
\end{proof}

\subsection{Uniform estimates for sublinear rank}
Work on $\mathcal G_n$ outside the exceptional event in
Lemma~\ref{lem:index}. If $4Mr\le n$ and $\A(z)<r\rho^2$,
Lemma~\ref{lem:calib} permits us to apply Lemma~\ref{lem:enumerate}
to $E_z$. By \eqref{eq:window} we have $j\le Md$.
Consequently the possible $H$ in \eqref{eq:smallframe} belong
to a deterministic list of size at most $e^{Cd^2}$, including
the choices of $j,G,B$. Restrict the list to matrices with
$\sqrt{\det H}\le e^{Cd}$.

For $0<u\le1$, a strict violation of $s_{2r}\ge r\rho^2 u^{1/r}$
on this good event gives a class below the threshold and hence
an independent lattice frame $Y$ with
\[
 \|YH^{-1/2}\|_F\le L\sqrt M\,\rho\sqrt d,\qquad
 v(Y/\rho)<u
\]
for one of these matrices $H$. We now count such frames on
\emph{all} of $X_n$, dropping the requirement that $W$ exist.
By \eqref{eq:rogers} and Lemma~\ref{lem:volume} with $m=d$,
the probability of any such frame is at most
\begin{equation}\label{eq:smallprob}
 \exp\!\big(C_3 d^2\log(en/d)\big)\,u^{n-d}.
\end{equation}

Set $J=2(C_3+3)$ and $u=\exp(-J d^2\log(en/d)/n)$.
Since $d\le n/2$, \eqref{eq:smallprob} is at most
$\exp(-3d^2\log(en/d))\le(en)^{-3d}$.
The sum over admissible even $d\ge2$ is $O(n^{-6})$.
Outside these exceptions we obtain simultaneously
\[
 \frac{s_{2r}}{r\rho^2}\ge u^{1/r}
   =\exp\!\left(-2J\frac dn\log(en/d)\right)
 \qquad (4Mr\le n).
\]
For $4Mr>n$ the negative
relative deviation is trivially at most $1\le 4Mr/n$.
Using monotonicity of $x\log(en/x)$ for $0<x\le n$ gives
\[
 \E\sup_{1\le r\le R}
 \left(1-\frac{s_{2r}}{r\rho^2}\right)_+
 \le C\,\frac Rn\log(en/R).
\]
By Lemma~\ref{lem:upper},
$s_{2r}\le s_{2r,k}\le s_{2r,r}\le r\lambda_n^2$.
Thus the same lower estimate holds for all prescribed genera,
and both upper deviations are bounded by
$(\lambda_n^2/\rho^2-1)_+$.
Lemma~\ref{lem:last} therefore gives \eqref{eq:uniform} at scale
$\rho^2$ for $n\ge3$. To pass to $\nu_n$, apply
$|\gamma x-1|\le \gamma|x-1|+|\gamma-1|$ with
$\gamma=\rho^2/\nu_n=1+O((\log n)/n)$ by \eqref{eq:balls}.
The case $n=2$ was treated in \S\ref{sec:random}.

For fixed $0<\varepsilon<1$, take $u=(1-\varepsilon/3)^{d/2}$
in \eqref{eq:smallprob}. If $R=o(n)$, then for all large $n$
we have $4MR\le n$ and $C_3(2R/n)\log(en/(2R))\le\varepsilon/24$.
For $d\le2R$ the exponent is then at most
$\varepsilon nd/24-\varepsilon d(n-d)/6\le-\varepsilon nd/24$.
Summing and using
\eqref{eq:last} with $t=\sqrt{1+\varepsilon/3}$, then changing
scale as above, gives failure probability $O_\varepsilon(e^{-c_\varepsilon n})$
at relative tolerance $\varepsilon$.

\section{Energy and prescribed genus}\label{sec:minimal}

Gromov's second proof in \S 2.E \cite[pp.~318--319]{Gr} uses
the energy of a map from the Jacobian of the source. We first
reduce the conformal structures in this argument to a finite
list, allowing the genus to decrease in the process. In minimal
genus the periods are necessarily independent. We obtain
\eqref{eq:minimal} in this case directly. The additional counting
needed for dependent periods occupies the next two sections.

\subsection{A covering estimate}
Use the Teichm\"uller metric, normalized as half the logarithm
of the least quasiconformal dilatation. We need a cover whose size depends explicitly on the
hyperbolic systole.

\begin{lemma}\label{lem:net}
For $g\ge2$, the locus of closed genus-$g$ surfaces of hyperbolic
systole at least $\epsilon$ has a $\delta$-net in moduli space
of cardinality at most
\[
 \exp\!\left(Cg\log\frac{Cg}{\epsilon\delta}\right)
 \qquad (0<\epsilon\le\epsilon_0,\ 0<\delta\le1),
\]
where $\epsilon_0>0$ is an absolute constant.
\end{lemma}

\begin{proof}
By Rafi and Tao \cite[Theorem A]{RT}, this locus has diameter
at most $C\log(g/\epsilon)$. Thus it lies in the projection of
a ball of radius $1+C\log(g/\epsilon)$ in Teichm\"uller space.
By Fletcher, Kahn and Markovic \cite[Theorem 4.3]{FKM}, each
ball of radius two in that space embeds with absolute bi-Lipschitz
constants in a real normed space of dimension $6g-6$. The
constants are uniform even for thin centers. The images of
a $\delta$-separated set lie in a norm ball of bounded radius
and are $c\delta$-separated. Comparing volumes of disjoint norm
balls of radius $c\delta/2$ gives a cover of the original ball
by at most $(C/\delta)^{6g-6}$ balls of radius $\delta$.

In particular a ball of radius two is covered by $e^{Cg}$ unit
balls. Given a cover of $B(x,s)$ by unit balls, doubling their
radii covers $B(x,s+1)$ since Teichm\"uller space is geodesic.
Iterating gives a cover by $\exp(Cg\log(g/\epsilon))$ unit balls.
Refine once at radius $\delta/2$ and project to moduli space.
Recenter each projected ball meeting the thick locus at a point
of that intersection and double its radius.
\end{proof}

\subsection{Reducing to finitely many energy forms}
Write $\mathcal D(f)=\tfrac12\int |df|^2$ for the Dirichlet
energy. For fixed $f$ it depends on the source metric only through
its conformal class. We allow continuous $W^{1,2}$ maps to $T$,
taking their periods from the induced map on integral first homology.
In an integral homology basis, let $W$ have these periods as
columns. Let $Q$ be the Gram matrix of the harmonic representatives
of the dual cohomology basis in the Hodge metric. Then
\begin{equation}\label{eq:dir}
 \mathcal D(f)\ \ge\ \tfrac12\tr(WQW^{\mathsf T}),\qquad
 \det Q=1 .
\end{equation}
Indeed, use the rows of $W$ to form linear combinations of the
harmonic forms. They integrate to a smooth map $h$ to $T$ with
the required periods and $2\mathcal D(h)=\tr(WQW^{\mathsf T})$.
The map $f-h$ induces zero on $\pi_1$ since $\Lambda$ is abelian.
On the source $\Sigma$ it therefore has a continuous lift $w$
to $\R^n$. Locally this lift is obtained by a smooth inverse
covering chart, so $w\in W^{1,2}(\Sigma,\R^n)$.
Weak integration by parts gives
$\mathcal D(f)=\mathcal D(h)+\tfrac12\|dw\|_2^2$.
The Hodge pairing is the product of the unimodular cup pairing
and the Hodge star, whose square is $-1$ and whose determinant
is one on real first cohomology. This proves \eqref{eq:dir}
also for disjoint unions, with block diagonal $Q$.

We also need the cup pairing of the source. Write $\Gamma$ for
its integral first cohomology with the Hodge metric and $\omega$
for its alternating cup pairing evaluated on the sum of the
fundamental classes. In the basis used in \eqref{eq:dir}, the rows of $W$ are
the coordinate vectors of the classes $f^*[dx_i]$, where $dx_i$
are the standard coordinate one-forms on $\R^n$, viewed on $T$.
They span a subspace $E\subseteq\Gamma_{\R}=\Gamma\otimes\R$.
Naturality gives
\begin{equation}\label{eq:rowrank}
 \rank B_z=\rank(\omega|_E)
\end{equation}
for the image class $z$. Equivalently $W$ describes the period
tensor in $\Lambda\otimes\Gamma$ whose squared Euclidean norm
is $\tr(WQW^{\mathsf T})$. The span $E$ is the image of
contraction of this tensor with target covectors. Contractions
with a basis of $\Lambda^*$ lie in $\Gamma$ and span $E$ over
$\R$, so $E$ is rational with respect to $\Gamma$.

\begin{lemma}\label{lem:templates}
For $n$ sufficiently large and $1\le k\le n$, there is a list
of at most $\exp(Ck\log n)$ Hodge lattices $\Gamma$ with their
cup pairings and integral bases, of ranks at most $2k$,
depending only on $n,k$, with the following property.
With $a=1/256$ as in \S\ref{sec:random}, suppose
$\lambda>10a\sqrt n$ and $s_{2r,k}<A\le r\nu_n$. Then some
listed $\Gamma$ admits a period matrix $W$ with lattice columns
in $\Lambda$ and row space $E$ such that
\begin{equation}\label{eq:templ}
 \rank(\omega|_E)=2r,\qquad
 \tr(WQW^{\mathsf T})\le 2A e^{C/n},
\end{equation}
where $Q$ is the Gram matrix of the listed basis.
\end{lemma}

\begin{proof}
Take a smooth map $f\colon\Sigma_k\to T$ with
$\rank B_{f_*[\Sigma_k]}=2r$ and area below $A$.
Give the source the metric $g_\eta=f^*g_T+\eta g_0$, where $g_0$ is a smooth background
metric. Since $\tfrac12\tr_{g_\eta}f^*g_T\le1$, the energy is
bounded by the area of $g_\eta$. This tends to the parametrized
area by dominated convergence as $\eta\downarrow0$.
Choose the conformal structure this way with energy below $A$,
and pass to the harmonic map with the same periods.

We control degeneration along both separating and nonseparating
geodesics. For period matrices in the separating case see Buser,
Makover, Muetzel and Silhol \cite[Theorem 1.2 and \S 4.2]{BMMS}.
Here we estimate the energy after capping the two ends.
Put $\epsilon=n^{-3}$. If a component of genus at
least two has hyperbolic systole $\ell<\epsilon$, choose a
systolic geodesic. It is simple and the collar lemma
\cite[Theorem 4.1.1]{Bu} gives a width-one collar on each side,
with metric
\[
 ds^2+\ell^2\cosh^2(s)\,d\theta^2,\qquad
 |s|<1,\quad \theta\in\R/\Z .
\]
This is conformal to a flat cylinder of circumference one and
height $c_0/\ell$, with $c_0=\int_{-1}^{1}(\cosh s)^{-1}\,ds$.
If the total energy is $\mathcal E$, some circular slice satisfies
\[
 \int_0^1 |f_\theta|^2\,d\theta\le 2\ell \mathcal E/c_0 .
\]
As long as $\mathcal E\le2A$, this is $O(1/n)$, less than
$\lambda^2$. By Cauchy--Schwarz the squared norm of the period
is at most this integral. Thus the period vanishes.

Cut along the slice and take it as $t=0$ in the flat cylinder
coordinate $t+i\theta$. On the side $\sigma t\ge0$, $\sigma=\pm1$,
use $z=\exp(\sigma 2\pi(t+i\theta))$ to attach the disk $|z|\le1$.
Lift the image of the slice to a closed curve $u$ in $\R^n$ with
mean $\bar u$. On each disk project the cone
\[
 s e^{\sigma 2\pi i\theta}\longmapsto
 \bar u+s(u(\theta)-\bar u),\qquad 0\le s\le1,
\]
to $T$. By polar integration and the circle Poincar\'e inequality
the sum of the cap energies is
\[
 \pi\int_0^1\left(|u-\bar u|^2+\frac{|u'|^2}{4\pi^2}\right)d\theta
 \le\frac1{2\pi}\int_0^1|u'|^2\,d\theta .
\]
The matching traces give continuous $W^{1,2}$ maps.
Replace them by harmonic maps with the same periods. The new total
energy is at most $(1+C\epsilon)\mathcal E$.

These operations preserve the sum of the image classes. Indeed,
for a symplectic homology basis the class is the sum of the
wedges of the paired periods, by evaluation on products of
one-classes. For a separating cut the bases of the two capped
surfaces give a symplectic basis before cutting, represented by
loops away from the caps. For a nonseparating cut choose the
slice as the first basis curve and a simple closed curve meeting
it transversely once with sign $+1$ as its partner. A regular neighborhood
of the pair is a torus with one boundary circle. Cutting it along
the slice and capping the two new circles turns it into a disk.
Hence a symplectic basis of its complement gives a symplectic
basis after capping, with periods unchanged. The discarded wedge
vanishes regardless of the transverse period.

Repeat, uniformizing each new component. A separating cut creates
two positive genera with the same sum and a nonseparating cut
reduces the genus by one. Thus $\sum_i(2g_i-1)$ over the components
of genera $g_i$ decreases at each cut. There are at most $2k$
cuts and the energy stays below $e^{Ck\epsilon} A\le2A$,
justifying the bound used at each step. Every component of genus
at least two is now $\epsilon$-thick. Discard any torus component
with dependent periods, since it represents zero.

For a genus-one component put its parameter $x+iy$ in the standard
modular fundamental domain. With periods $u,v$ the harmonic energy
is $(y|u|^2+y^{-1}|v-xu|^2)/2$. Since $|u|\ge\lambda$, we have
$\sqrt3/2\le y\le Cn$ and $|x|\le1/2$. This region has a
$1/n$-net of polynomial size by a Euclidean grid, since the
Teichm\"uller metric here is a constant multiple of the
hyperbolic metric.

Use Lemma~\ref{lem:net} with $\delta=1/n$ on the other
components. The total genus is between $r$ and $k$ by
\eqref{eq:rowrank}. There are at most $2^k$ ordered lists of
positive genera of sum at most $k$. Choosing a net point on
each component therefore costs at most $\exp(Ck\log n)$ choices. Pull back the harmonic maps $f_i$
to these surfaces by orientation-preserving quasiconformal
homeomorphisms $\phi_i$
of dilatation $K_i\le e^{4/n}$. Since $f_i$ is smooth, the
Sobolev chain rule and the singular value ratio bound give
almost everywhere
\[
 |d(f_i\circ\phi_i)|^2
 \le K_i J_{\phi_i}\bigl(|df_i|^2\circ\phi_i\bigr).
\]
The area formula for quasiconformal maps bounds the increase
in total energy by the factor $\max_i K_i$. Fix integral bases
on the chosen surfaces and take the corresponding block matrices
$Q$. Allowing all lattice period columns in $W$ absorbs every
change of marking. Apply \eqref{eq:dir} and \eqref{eq:rowrank}
to these maps and their new row space to get \eqref{eq:templ}.
\end{proof}

\subsection{Counting frames, including full rank}
We apply the next bound to $Q$ and its restrictions.
Write $C_{\mathrm E}$ for the constant in the exponential of
\eqref{eq:templ}.

\begin{lemma}\label{lem:framebound}
Let $1\le j,d\le n$, $0<t<1$, and let $S$ be a fixed positive
definite matrix of order $j$. Write $H=\sqrt{\det S}$.
Consider the event that $\lambda>10a\sqrt n$ and there are $j$
independent columns $V$ in $\Lambda$ satisfying
\begin{equation}\label{eq:fixedframe}
 \tr(VSV^{\mathsf T})\le d\nu_n(1-t)e^{C_{\mathrm E}/n}.
\end{equation}
It is empty unless $H\le(C\sqrt d)^j$, and its probability is at most
\begin{equation}\label{eq:frametail}
 H^{-n}(d/j)^{nj/2}
 \exp\!\left(Cj+C n\log n\,\mathbf{1}_{\{j=n\}}-tnj/4\right).
\end{equation}
\end{lemma}

\begin{proof}
The product of the singular values of $VS^{1/2}$ is $v(V)H$
and is at most $(Cd n/j)^{j/2}$ by the arithmetic-geometric
mean inequality. The lattice generated by $V$ has first minimum
at least $\lambda$, so
$v(V)\ge\omega_j(\lambda/2)^j\ge(\lambda/\sqrt j)^j$.
This gives the asserted cutoff.

For $j<n$, \eqref{eq:rogers} and \eqref{eq:balls} bound the
probability by
\[
 H^{-n}\left((d/j)(1-t)e^{C_{\mathrm E}/n}\right)^{nj/2}.
\]
For $j=n$, one column must be removed first. Minkowski's theorem
gives a primitive integral vector of squared $S$-norm at most
$4\rho_n^2 H^{2/n}\le Cn^2$ by the cutoff. Complete it to the
last column of an integral unimodular matrix $D$ fixed for this
$S$. Replacing $(S,V)$ by $(D^{\mathsf T}SD,VD^{-\mathsf T})$
preserves \eqref{eq:fixedframe} and independence. The change of
basis need not be symplectic. Write the transformed matrices as
\[
 S=\begin{pmatrix}S_0&u\\u^{\mathsf T}&b\end{pmatrix},
 \qquad V=[V_0,v],\qquad b\le Cn^2 .
\]
Completing the square gives
\[
 \tr(VSV^{\mathsf T})
   =\tr(V_0 S' V_0^{\mathsf T})+b|v+V_0u/b|^2,\qquad
 S'=S_0-uu^{\mathsf T}/b .
\]
Discard the square. Since $\det S'=H^2/b$ and the $n-1$ remaining
columns are independent, the preceding volume estimate gives
\[
 H^{-n}b^{n/2}
   \left(\frac{d}{n-1}(1-t)e^{C_{\mathrm E}/n}\right)^{n(n-1)/2}.
\]
Now use $(1-t)^{n(n-1)/2}\le e^{-tn^2/4}$ and
\[
 \frac{(d/(n-1))^{n(n-1)/2}}{(d/n)^{n^2/2}}
 =\left(\frac nd\right)^{n/2}
  \left(\frac{n}{n-1}\right)^{n(n-1)/2}
 \le e^{Cn\log n}.\qedhere
\]
\end{proof}

\subsection{The minimal genus estimate}
At $k=r$ the row space in Lemma~\ref{lem:templates} must be
the entire $2r$-dimensional cohomology. Thus $W$ has $2r$
independent period columns. Apply Lemma~\ref{lem:framebound}
with $j=d=2r$, $S=Q$ and $H=1$. The full-rank cost is absorbed
by $\exp(Cr\log n)$. Summing over the list gives
\begin{equation}\label{eq:mintail}
 \Prob\{\lambda>10a\sqrt n,\ s_{2r,r}<(1-t)r\nu_n\}
 \le \exp(Cr\log n-ctrn).
\end{equation}
Take $t=K\log n/n$ with $K$ sufficiently large and sum over
$r$. Including the exceptional event of small $\lambda$, the
probability of any such deficit is $O(n^{-3})$. Negative relative
deviations are bounded by one. With $\gamma=\rho_n^2/\nu_n$,
the positive deviations are bounded simultaneously by
\[
 \gamma(\lambda_n^2/\rho_n^2-1)_++|\gamma-1| .
\]
By \eqref{eq:balls} and \eqref{eq:last} this bound has
expectation $O((\log n)/n)$ for $n\ge3$. This proves
\eqref{eq:minimal} after enlarging the constant for the finitely
many small dimensions. At fixed tolerance, \eqref{eq:mintail},
\eqref{eq:balls} and \eqref{eq:last} give an exponential tail.

\section{A uniform count of sublattices}\label{sec:heightcount}

When the periods are dependent, their relations select a rational
subspace of the first cohomology of the source. We need to sum
over such subspaces in a metric that can be far from the standard
one. We do this here for a general Euclidean lattice. The
symplectic structure of the Hodge lattice will enter in
\S\ref{sec:prescribed}.

\subsection{Filtrations and relative covolume}
Write $H(P)$ for the covolume of a lattice $P$ in its real span,
with $H(0)=1$. A sublattice is any subgroup, including those of
finite index in their saturation. Quotients by primitive sublattices
carry the orthogonal projection metric. Call $L$ \emph{stable}
if $H(L)=1$ and $H(P)\ge1$ for every sublattice $P$.
We use the canonical filtration of Stuhler, as described by
Grayson \cite[\S 1 and Discussion 7.1]{Gray} and by Regev and
Stephens-Davidowitz \cite{RS}. We recall the facts we need,
including our sign convention for slopes.

Consider a filtration by primitive sublattices
\[
 0=L_0\subset L_1\subset\cdots\subset L_\ell=L,
 \qquad L_i/L_{i-1}=e^{\beta_i}B_i
\]
where $B_i$ is stable. The real spaces $V_i=\operatorname{span}L_i$
give an orthogonal decomposition by $V_i\cap V_{i-1}^{\perp}$.
For a subspace $F\subseteq V_\ell$ put
\begin{equation}\label{eq:weight}
 w(F)=\sum_i\beta_i\big(\dim(F\cap V_i)-\dim(F\cap V_{i-1})\big).
\end{equation}
Each dimension increment is the dimension of the image of
$F\cap V_i$ in $V_i/V_{i-1}$, hence is monotone under inclusion
of subspaces. Write $w(P)$ for the weight of the span of $P$ and put
\[
 H_0(P)=H(P)e^{-w(P)}.
\]
Then $H_0(P)\ge1$. Indeed, project $P$ to the last quotient.
Its covolume before projection is at least the product of the
covolumes of $P\cap L_{\ell-1}$ and of the projection. This
follows by taking volumes first in the intersection and then
projecting the remaining vectors off $V_{\ell-1}$. Iterate and
use stability of the $B_i$. The intersections have the required
ranks because the spaces are rational.

The \emph{canonical filtration} is the unique one in which
the slopes $\beta_i$ increase strictly. To construct it, minimize
$(\log H(P))/\rank P$ over nonzero sublattices, choosing a
minimizer of largest rank. Existence follows from discreteness
of the exterior power lattices.
The chosen sublattice is primitive and stable after rescaling.
Repeat in the quotient. Lifting a sublattice of the quotient
with its full kernel multiplies the covolumes, so maximality
forces the slopes to increase strictly. Conversely, in any such
filtration $H(P)\ge e^{w(P)}$ forces every sublattice of minimal
slope into $L_1$, proving uniqueness by induction.

For a primitive sublattice $P\subseteq L$ one has
\begin{equation}\label{eq:dualvol}
 H(L^*\cap(\operatorname{span}P)^\perp)=H(P)/H(L)
\end{equation}
by dualizing the projection. Thus stable lattices have stable
duals. Taking annihilators in reverse order dualizes each quotient
and negates the slopes, giving the canonical filtration of $L^*$.
Two further consequences will be useful. First, any filtration
with stable quotients makes the whole lattice stable. Second,
\begin{equation}\label{eq:defect}
 D(L):=\max_{P\subseteq L}H(P)^{-1}
      =\exp\!\left(\sum_{\beta_i<0}(-\beta_i)\rank B_i\right)
\end{equation}
for the canonical filtration, since the prefix with negative
slopes realizes this value.

\begin{theorem}\label{thm:heightcount}
Let $L$ have rank $m\ge1$ and fix a filtration as above with
$|\beta_i|\le1/2$, in any order. For $0\le j\le m$ and real
$s\ge m+1$,
\begin{equation}\label{eq:heightcount}
 \sum_{\substack{P\subseteq L\\\rank P=j}} H_0(P)^{-s}
 \le \binom mj C^j
       \exp\!\left(\frac{Cj(m-j)}{\log(em)}\right).
\end{equation}
\end{theorem}

For a stable lattice with its one-step filtration, $H_0=H$.
When $j\ge1$ the sum is then Koecher's generalized Epstein
zeta function \cite{Koe} at $s/2$ in the convention of
Terras \cite[p.~173, (1)]{Te}. Kim \cite[Theorems 1.3--1.4]{KimC}
counts primitive and arbitrary sublattices by ordinary covolume,
with constants depending on the ambient dimension. Here we
need a bound for $H_0$ uniform in the filtration and both ranks.
For example, if $j$ and $m-j$ are proportional to $m$, the
logarithm of the bound in \eqref{eq:heightcount} is $o(m^2)$.
This is the scale needed to preserve the leading term in the
area problem.

For a stable lattice in the one-step case with $j=1$, the sum
is half the vector sum since each subgroup has two generators.
Eisenberg, Regev and Stephens-Davidowitz
\cite[Theorem 1.3]{ERS} proved the sharp comparison with $\Z^m$
in that case. It extends to $j=m-1$ for $m\ge2$, by matching
primitive hyperplanes with primitive dual lines in
\eqref{eq:dualvol} and summing over indices by \eqref{eq:hnf}.
We adapt their strategy of maximizing on the stable locus and
splitting at a boundary point, following the Gaussian argument
of \cite{RS}. In higher rank, lifting a
sublattice from a quotient introduces a sum over linear maps.
Lemma~\ref{lem:matrixsum} controls its cost.

\subsection{A sum over lattices of matrices}
Identify $X\otimes Y$ for Euclidean lattices of ranks $a,b$
with the lattice generated by $xy^{\mathsf T}$ in the space of
$a$ by $b$ matrices, using orthonormal coordinates.

\begin{lemma}\label{lem:matrixsum}
For integer $s\ge a+b+1$, any real $a$ by $b$ matrix $T_0$ and
$\delta=e^{-1}$,
\begin{equation}\label{eq:matrixsum}
 \sum_{T\in T_0+\delta(X\otimes Y)}
  \det(I+T^{\mathsf T}T)^{-s/2}
 \le D(X)^b D(Y)^a\exp\!\left(\frac{Cab}{\log s}\right)
\end{equation}
when $a,b>0$. If either rank is zero the sum is one.
\end{lemma}

\begin{proof}
For an invertible linear contraction $A$, a lattice $M$ in its
Euclidean space and a shift $v$, Poisson summation gives
\begin{equation}\label{eq:poisson}
 \sum_{x\in AM+v}e^{-\pi |x|^2}
 \le |\det A|^{-1}\sum_{x\in M}e^{-\pi |x|^2}.
\end{equation}
Indeed, discard the phases in the dual sum and use
$|A^{-\mathsf T}y|\ge|y|$. We may rescale the Gaussian.

We first reduce to stable $X,Y$ and zero shift. Use the identity
\[
 \det(I+T^{\mathsf T}T)^{-s/2}
 =\int_{\R^{b\times s}}
   e^{-\pi\|R\|_F^2-\pi\|TR\|_F^2}\,dR .
\]
Almost every $R$ has rank $b$. Apply \eqref{eq:poisson} on
the image of the injection $T\mapsto TR$ to remove the shift.
In $X$ contract each positive canonical slope to zero, multiplying
its orthogonal layer by $e^{-\beta_i}$. This only increases the
centered sum since left contraction decreases $\|TR\|_F$.
Next expand the negative slopes to zero. The determinant of this
expansion is $D(X)$ by \eqref{eq:defect}. Left multiplication by
its inverse on the image of $T\mapsto TR$ has determinant
$D(X)^{-b}$, since each row belongs to the same $b$-space.
By \eqref{eq:poisson} the old sum is bounded by $D(X)^b$ times
the new sum. The resulting lattice has stable quotients and is
stable. Transpose $T$ and repeat for $Y$, using
$\det(I+TT^{\mathsf T})=\det(I+T^{\mathsf T}T)$. All sums and
integrals involve nonnegative terms.

We may now take $X,Y$ stable and $a\le b$. Choose a basis of
$X^*$ by lifting a shortest nonzero vector in each successive
orthogonal quotient. These vectors are primitive in the respective
quotients. In Gram--Schmidt coordinates the basis matrix is upper
triangular with diagonal $h_1,\ldots,h_a>0$. Its inverse transpose
is a lower triangular basis matrix of $X$. Thus we can sum the rows
of $T$ from last to first. For fixed earlier rows, row $i$ runs
once over a translate of $(\delta/h_i)Y$.

If $U$ consists of the rows before a row $t$, put
$B=(I+U^{\mathsf T}U)^{-1/2}$. The determinant lemma gives
\[
 \det(I+U^{\mathsf T}U+t^{\mathsf T}t)
 =\det(I+U^{\mathsf T}U)(1+|tB|^2).
\]
At exponent $q$, sum $(1+|tB|^2)^{-q/2}$ using
\eqref{eq:poisson} with the contraction $B$, integrated against
the gamma density for $(1+x)^{-q/2}$. The cost of removing $B$
and the shift is at most $(\det B)^{-1}$, which lowers the exponent
on the previous rows from $q$ to $q-1$. Thus the centered sum
is at most
\begin{equation}\label{eq:rowproduct}
 \prod_{i=1}^a R_{s-a+i}(h_i),\qquad
 R_q(h)=\sum_{y\in Y}(1+\delta^2 |y|^2/h^2)^{-q/2}.
\end{equation}

For $x>0$ put $\theta_Y(x)=\sum_{y\in Y}e^{-\pi x^2|y|^2}$.
We use
\begin{equation}\label{eq:thetastable}
 \theta_Y(x)^{1/b}\le 1+C/x .
\end{equation}
For $b=1$ this follows by comparison of the Gaussian sum on $\Z$
with its integral. For $b\ge2$ and $x\ge1$ we use the estimate
$(1-e^{-x^2/(2e)})^{-1}$ for the left side by Letwin, Reis and
Rothvoss \cite[Corollary 4.4, (4.6)]{LRR}, with Gaussian
parameter $1/x$. For $x<1$ use \eqref{eq:poisson} at scale one.
Let $U_q$ have the gamma distribution of shape $q/2$ and rate one.
Then
\[
 R_q(h)=\E\theta_Y\!\left(\frac{\delta}{h}\sqrt{U_q/\pi}\right).
\]
Here $q\ge s/2$ and $q>b$. By log-convexity of $\Gamma$ on
$[1/2,q/2]$ and Stirling's formula,
\[
 \|U_q^{-1/2}\|_{L^b}
 =\left(\frac{\Gamma((q-b)/2)}{\Gamma(q/2)}\right)^{1/b}
 \le \left(\frac{\Gamma(1/2)}{\Gamma(q/2)}\right)^{1/(q-1)}
 \le C/\sqrt s .
\]
Taking the $L^b$ norm in \eqref{eq:thetastable} at
$x=\delta\sqrt{U_q/\pi}/h$ gives
$R_q(h)^{1/b}\le 1+Ch/\sqrt s$ by the triangle inequality.
Hence $\log R_q(h)\le Cbh/\sqrt s$.

It remains to bound the sum of the projected lengths. Each prefix
product of the $h_i$ is at least one by stability of $X^*$, and
the full product is one. Hence $h_i\le\sqrt a$ by Minkowski's
theorem in the quotient. More generally, for any block of length
$\ell$ beginning at $i$,
\[
 \prod_{\nu=i}^{i+\ell-1}h_\nu\ge(h_i/\sqrt \ell)^\ell .
\]
Indeed the block generates in that quotient an $\ell$-lattice
of minimum at least $h_i$. For $0<x\le1$ mark the indices with
$h_i>x\sqrt s$. Partition the suffix starting at the first mark
into blocks beginning at the successive marks. Its product is at
most one, so
\[
 \sum_{\text{blocks}}\ell\log(s/\ell)\le 2a\log(1/x).
\]
Each term on the left is at least $c\log s$ by concavity on
$1\le \ell\le a\le s/2$. Integrating the resulting bound for the
number of marks over $0<x\le1$ yields
$\sum_i h_i/\sqrt s\le Ca/\log s$. Substitution in
\eqref{eq:rowproduct} proves the lemma.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:heightcount}}
As $H_0\ge1$, it suffices to take the integer $s=m+1$. Full-rank sums are
bounded by an absolute constant. Indeed $H_0(P)=[L:P]$ at full
rank, and Hermite normal form gives
\begin{equation}\label{eq:hnf}
 \sum_{[L:P]<\infty}[L:P]^{-s}
   =\prod_{i=0}^{m-1}\zeta(s-i)
   \le\prod_{i=2}^\infty\zeta(i)<\infty .
\end{equation}
For the identity, sum over positive diagonal entries, each with
the number of choices for the reduced entries in its column.
The rank-zero sum is one.

\smallskip
\noindent\emph{Splitting a stable factor.}
First suppose the filtration has only one step. Scaling it to
slope zero preserves $H_0$, so consider the sum
$Z_j(L,s)=\sum_{\rank P=j}H(P)^{-s}$ over a stable lattice, with
$0<j<m$. We maximize this sum on the stable locus.

We justify termwise differentiation. First take $L=\Z^m$.
Project a rank-$j$ sublattice onto $j$ coordinates of maximal
absolute minor $D$ in a basis matrix. The projected lattice has
index $D$. Each remaining graph row lies in its dual and has
coefficients in $[-1,1]$ by Cramer's rule, giving at most $3^j D$
choices as in Lemma~\ref{lem:enumerate}.
Since $H(P)\ge D$, the sum converges by \eqref{eq:hnf} in
dimension $j$ with exponent $s-m+j$. On a compact set of invertible
changes of basis the volume distortion of a $j$-plane is bounded
above and away from zero with bounded first and second derivatives,
by compactness of the Grassmannian. This gives local uniform
convergence including those derivatives.

The stable locus is closed and its first minimum is at least one,
so it is compact by Mahler's criterion. At a maximizing lattice
vary $L$ by $e^{tA}$ with $A$ symmetric and trace free.
Writing $\Pi$ for the orthogonal projection onto the span of $P$
and $f(t)=\log H(e^{tA}P)$, differentiation of the Gram determinant
gives
\[
 f'(0)=\tr(\Pi A),\qquad
 f''(0)=2\|(I-\Pi)A\Pi\|_F^2 .
\]
Sum over a Frobenius orthonormal basis of such $A$. The sum of
$f'(0)^2$ is $\|\Pi-(j/m)I\|_F^2=j-j^2/m$. The sum of $f''(0)$
is $j(m-j)$, as one sees in coordinates diagonalizing $\Pi$.
Consequently
\[
 \sum_A\left.\frac{d^2}{dt^2} Z_j(e^{tA}L,s)\right|_{t=0}
   =s j(m-j)(s/m-1) Z_j(L,s)>0 .
\]
The maximum therefore lies on the boundary. Some nonzero proper
primitive sublattice has covolume one. Otherwise all the strict
inequalities for such sublattices would persist locally, since
only finitely many have bounded covolume. Both it and the
quotient are stable, the latter by lifting sublattices. We can
thus split a maximizing stable lattice into two filtration steps
of slope zero without changing any weight.

\smallskip
\noindent\emph{Summing over lifts.}
In a filtration with at least two steps let $A$ be a nonzero
proper prefix of rank $c$ and $B=L/A$ the quotient. They inherit
the corresponding filtrations. For a rank-$j$ sublattice $P$
put $M=P\cap A$ and let $N$ be its image in $B$. Write
\[
 p=\rank M,\qquad b=\rank N=j-p,\qquad a=c-p .
\]
Set
$\overline M=A\cap\operatorname{span}M$,
$u=[\overline M:M]$ and $X=A/\overline M$.
For fixed $M,N$, lift a basis of $N$ to $L$. The sublattices $P$
are obtained by changing these lifts independently by elements of
$A/M$. After projection off the span of $M$ their real spans are
graphs of maps $T\colon\operatorname{span}N\to\operatorname{span}X$.
The maps run over a translate of $X\otimes N^*$, each with
multiplicity $u^b$ from the finite group $\overline M/M$.
The weights add, since a prefix after $A$ is the inverse image
of the corresponding prefix in $B$. Taking the volume of the
graph gives
\begin{equation}\label{eq:graphcov}
 H_0(P)=H_0(M)H_0(N)\det(I+T^{\mathsf T}T)^{1/2}.
\end{equation}

We claim that
\[
 D(e^{1/2}X)\le H_0(\overline M),\qquad
 D(e^{1/2}N^*)\le H_0(N).
\]
For the first estimate, lift a rank-$f$ sublattice $F$ of $X$
to its full inverse image $M'$ in $A$. Then
$H(M')=H(\overline M)H(F)$ and
$w(M')\ge w(\overline M)-f/2$. Indeed every graded dimension
in \eqref{eq:weight} is monotone under inclusion and
$|\beta_i|\le1/2$. Since $H_0(M')\ge1$, the first estimate follows.
For the second, a primitive rank-$f$ sublattice of $N^*$ has
covolume $H(N')/H(N)$ by \eqref{eq:dualvol}, where $N'$ is its
annihilator in $N$. Use $w(N')\ge w(N)-f/2$. It suffices to
consider primitive sublattices in both estimates.

Apply \eqref{eq:matrixsum} to $e^{1/2}X,e^{1/2}N^*$, so
that $\delta$ cancels the two scalings. Since
$uH_0(\overline M)=H_0(M)$, the sum of $H_0(P)^{-s}$ over the
lifts in \eqref{eq:graphcov} is at most
\[
 \exp(Cab/\log s)\, H_0(M)^{-(s-b)} H_0(N)^{-(s-a)} .
\]
Both exponents satisfy $s-b\ge c+1$ and $s-a\ge m-c+1$.

\smallskip
\noindent\emph{Cost of the recursion.}
Sum over $M,N$ and repeat in the two smaller dimensions,
lowering each exponent to one more than its dimension.
At a single filtration step we may first pass to the maximizing
stable lattice as above. Stop at rank zero or full rank.
The number of terms in the resulting bound is at most
$\binom mj$ by induction, since
$\sum_p\binom cp\binom{m-c}{j-p}=\binom mj$. Each term has at
most $j$ leaves of positive rank, so the endpoint factors cost
at most $C^j$.

To bound the exponential factors of a term, give each leaf as
many positions as its dimension. Mark all positions of full-rank
leaves and none of the others. At a split of a node of dimension
$v$, the product $ab$ counts pairs formed by an unmarked position
on the left and a marked position on the right. Each pair is
counted at most once, at its first separation. Thus nodes with
$v\ge\sqrt m$ contribute at most $Cj(m-j)/\log(em)$ to the
logarithm. The maximal subtrees of dimension below $\sqrt m$
are disjoint. They contain at most $\sqrt m\min(j,m-j)$ such
pairs in total. This is also at most $Cj(m-j)/\log(em)$,
which proves \eqref{eq:heightcount}.

\subsection{Dependence on the Gaussian estimate}\label{sec:gaussian}
For the asymptotic equivalent \eqref{eq:gromovmean} alone one can
also use the earlier reverse Minkowski theorem
\cite{RS}. Indeed, it gives $\theta_Y(\tau)\le3/2$ for
$\tau=C\log(es)$ when $b\le s$. As $|y|\ge1$ for $0\ne y\in Y$,
the nonzero terms for $x\ge\tau$ decrease by a factor at least
$e^{\pi(x^2-\tau^2)}$. For $x<\tau$ apply \eqref{eq:poisson}.
Together these give $\theta_Y(x)^{1/b}\le 1+C\tau/x$.
In the proof of Lemma~\ref{lem:matrixsum} this yields
\[
 \log R_q(h_i)\le b\log(1+C\tau h_i/\sqrt s).
\]
Mark the indices at $x=(\log(es))^{-2}$. There are at most
$Ca\log\log(es)/\log s$ marks, each costing at most
$Cb(1+\log\log(es))$. At each other index the cost is
$O(b/\log s)$. Thus the same argument gives \eqref{eq:matrixsum}
with an extra factor $(1+\log\log(es))^2$ in the exponent.
The recursion gives the corresponding factor
$(1+\log\log(em))^2$ in \eqref{eq:heightcount}. This still gives
a logarithmic cost $o(jn)$ uniformly for $j\le m\le2n$ as
$n\to\infty$, which suffices for the equivalent in \S\ref{sec:prescribed}.
In \eqref{eq:excess} this argument replaces $1/\log n$ by
$(1+\log\log(en))^2/\log n$.

\section{The leading term at prescribed genus}\label{sec:prescribed}

We now handle dependent periods. Simply counting all small
sublattices of the Hodge lattice would be sensitive to arbitrarily
short directions. We will discard some directions and shorten
others. The rank of the cup pairing controls the resulting change
of covolume.

\subsection{A symplectic rank estimate}
Fix a Hodge lattice $\Gamma$ from Lemma~\ref{lem:templates}.
The Hodge star gives an orthogonal complex structure $J$ such that
$\omega(x,y)=\langle Jx,y\rangle$ and $J\Gamma=\Gamma^*$, the
latter by unimodularity. Let $\alpha_i$ be the slopes of the
canonical filtration of $\Gamma$, with real prefixes $V_i$.

Discard the prefix of slopes $<-1/2$ by orthogonal projection
and multiply each remaining orthogonal layer by
$e^{\beta_i-\alpha_i}$, where $\beta_i=\min(\alpha_i,1/2)$.
Write $\pi$ for this linear contraction and
$L=\pi\Gamma$. We first take a quotient by a primitive prefix
and then an invertible map on the quotient. Thus $L$ is a lattice
and the remaining prefixes are primitive. Each successive quotient
is scaled by $e^{\beta_i-\alpha_i}$, so its new slope $\beta_i$
lies in $[-1/2,1/2]$. Write $w$ for the weight in
\eqref{eq:weight}. All these choices depend only on $\Gamma$.

\begin{lemma}\label{lem:symplectic}
Let $E\subseteq\Gamma_{\R}$ and $d=\rank(\omega|_E)$.
For $F=\pi E$ and $j=\dim F$ one has
\begin{equation}\label{eq:symplectic}
 d\le j+2w(F)\le 2j .
\end{equation}
\end{lemma}

\begin{proof}
For $0<x<1/2$ let $U_x$ be the prefix of slopes $<-x$.
Write $V_{\le x}$ for the prefix of slopes $\le x$.
By duality of the canonical filtration and the isometry
$J\colon\Gamma\to\Gamma^*$ we have $J U_x=V_{\le x}^{\perp}$.
Thus the symplectic annihilator $U_x^\omega$ equals $V_{\le x}$.
Put
\[
 c_x=\dim(E\cap U_x),\qquad
 t_x=\dim E-\dim(E\cap U_x^\omega).
\]
The map $E\to E^*$ induced by $\omega$ has rank at most $t_x$
on $E\cap U_x$, since those functionals vanish on
$E\cap U_x^\omega$. Thus $d\le\dim E-c_x+t_x$. Now
\[
 2\int_0^{1/2}(\dim E-c_x+t_x)\,dx=j+2w(F).
\]
To check this identity, consider an increment of one in
$\dim(E\cap V_i)$ at slope $\alpha_i$. Its contribution to
the integral with the factor two is zero below slope $-1/2$,
$1+2\alpha_i$ between $-1/2$ and $1/2$, and two above $1/2$.
For every prefix containing $\ker\pi$ we have
$F\cap\pi V_i=\pi(E\cap V_i)$. Thus projection deletes the initial
increments and leaves the others unchanged, giving the same
contributions on the right. This proves the first inequality, and the
second follows from $\beta_i\le1/2$.
\end{proof}

\subsection{Counting the projected periods}
Let $1\le r\le k\le K\le n$, $d=2r\le n$, and $0<t<1$.
Suppose $\lambda>10a\sqrt n$ and
$s_{2r,k}<(1-t)r\nu_n$. Apply Lemma~\ref{lem:templates}
with $A=(1-t)r\nu_n$. Project its period tensor by
$\mathrm{Id}\otimes\pi$. The tensor in $\Lambda\otimes L$ so
obtained has squared norm at most $d\nu_n(1-t)e^{C_{\mathrm E}/n}$.
Its row space $F=\pi E$ is rational with respect to $L$
because $E$ is spanned by vectors of $\Gamma$ and $\pi\Gamma=L$.
By Lemma~\ref{lem:symplectic} and the number of rows we have
$r\le j=\dim F\le n$.

Let $P=L\cap F$, a primitive sublattice of rank $j$.
For each such $P$ fix a basis
in advance and write $S$ for its Gram matrix. Since $P$ is
primitive the projected tensor lies in $\Lambda\otimes P$,
as seen by extending the basis to $L$. Its coefficients in the
chosen basis are $j$ linearly independent vectors of $\Lambda$,
since the row space has dimension $j$. Their matrix $V$
satisfies \eqref{eq:fixedframe}, with $H=H(P)$. The key
cancellation in \eqref{eq:frametail} is
\begin{equation}\label{eq:cancel}
 H(P)^{-n}(d/j)^{nj/2}
 \le H_0(P)^{-n},
\end{equation}
because $j\log(d/j)\le d-j\le2w(P)$ by \eqref{eq:symplectic}. This also covers
$j>d$, when the radical of $\omega|_E$ has dimension
$\dim E-d\ge j-d$.

Set $m=\rank L\le2K$ and $s=\max(n,m)+1$.
By Lemma~\ref{lem:framebound} only sublattices satisfying
$H_0(P)\le e^{j/2}(C\sqrt d)^j$ need be counted. Thus
\[
 H_0(P)^{-n}\le
  \exp\!\big(C(1+(2K-n)_+)j\log n\big)\,H_0(P)^{-s}.
\]
This cutoff is useful even at $m=n$, where the series with
exponent $n$ need not converge. By Theorem~\ref{thm:heightcount}
the sum of $H_0(P)^{-s}$ at rank $j$ is at most
$\exp(C j n/\log n)$, using $m\le2n$ and the monotonicity of
$u/\log(eu)$ for $u\ge1$. We may include nonprimitive
sublattices in this last sum, since we have already used
\eqref{eq:cancel} on every contributing $P$.

For each $\Gamma$, sum \eqref{eq:frametail} first over $P$.
The union over the lists for $k\le K$ and over $d$ costs
$\exp(C n\log n)$, which also absorbs the exceptional factor
for $j=n$. Thus, for $1\le R\le n/2$, the probability of any
of the above deficits with $r\ge R$ and $\lambda>10a\sqrt n$
is at most
\begin{equation}\label{eq:prescribedtail}
 \sum_{R\le j\le n}\exp\!\left(
 C n\log n+\frac{Cjn}{\log n}
 +C(2K-n)_+j\log n-\frac{tnj}{4}\right).
\end{equation}

Take $R=\lfloor\sqrt n\rfloor$ and
$t=C'\big(1/\log n+(2K-n)_+(\log n)/n\big)$.
For $C'$ sufficiently large the bound is $O(n^{-3})$ when
$t<1$. When $t\ge1$ the bound on relative deficits is automatic.
The small-systole exception has probability $O(e^{-cn})$.
The maximal positive deviation has expectation $O((\log n)/n)$
by \eqref{eq:last} and \eqref{eq:balls}. For $r<R$ we use
\eqref{eq:uniform}, whose right side is $O((\log n)/\sqrt n)$
at this $R$. Hence
\begin{equation}\label{eq:excess}
 \E\max_{\substack{2r\le n\\1\le r\le k\le K}}D_{r,k}
 \le C\left(\frac1{\log n}+
              \frac{(2K-n)_+\log n}{n}\right)
 \qquad(1\le K\le n).
\end{equation}
Taking $K=\lfloor n/2\rfloor$ in \eqref{eq:excess} proves
\eqref{eq:prescribed} and hence \eqref{eq:gromovmean}.
In fact the equivalent persists if $(2K-n)_+=o(n/\log n)$.
In this range, at any fixed positive tolerance, the estimates
in \S\ref{sec:small} for $r<R$ and \eqref{eq:prescribedtail}
for $r\ge R$, together with \eqref{eq:last}, give an exponentially
small failure probability. This completes the proof of
Theorem~\ref{thm:random}.

\section{Jacobians and the trace condition}\label{sec:examples}

\subsection{Sharpness in Theorem~\ref{thm:rank}}
We recall the normalization that connects area to the period
matrix. For a compact Riemann surface $C$ of genus $g$, let
$J(C)$ be its Jacobian with the metric of the principal
polarization. The based Abel--Jacobi map $j\colon C\to J(C)$
induces the integral period identification on first homology.
Thus the class $j_*[C]$ has a unimodular alternating pairing $Q$
of rank $2g$. In a corresponding symplectic coframe the
K\"ahler form is $\sum_{i=1}^g x_i\wedge y_i$, and each paired
term integrates to one on $C$. Since $j$ is holomorphic, the
form calibrates the curve and its area is $g$. See
\cite[\S 2.D.3, pp.~309--310]{Gr}.

By Buser and Sarnak \cite[(1.8), (1.13), pp.~28--29, 47--48]{BS}
one can choose $C_g$ in each sufficiently large genus so that
$J_g=J(C_g)$ has systole $\ell_g$ satisfying
\begin{equation}\label{eq:bs}
 \ell_g^2\ge c\log(g+1).
\end{equation}
Indeed their Hodge Gram matrix $P$ on cohomology and the dual
matrix $P^{-1}$ on homology have the same minimum. The relation
$PJP=J$ for the standard symplectic matrix $J$ gives
$P^{-1}=J^{\mathsf T}P J$. The lower bound on the supremum
in \cite[(1.13)]{BS} suffices by taking a Jacobian within a factor
two of that supremum. We decrease $c$ to include all $g\ge1$.
We have $s_{2g,g}(J_g)\le g$, proving the sharpness assertion
in Theorem~\ref{thm:rank}.

\subsection{Two examples with exact trace}
In both constructions below put $\ell=\sqrt{\log(g+1)}$.
Use orthogonal products and take the extra circles to have
circumference $\ell$. The ambient systole then satisfies
$\lambda^2\asymp\log(g+1)$. We write $C_g$ also for the based
curve in $J_g$, so $0\in C_g$.

\begin{proof}[Proof of Theorem~\ref{thm:trace}]
First take
\[
 T=J_g\times E\times E',\qquad I(x)=-x,
\]
where $E,E'$ are square two-tori. Choose $p\in E$ with $2p\ne0$.
Take the sum of $C_g\times\{p\}\times\{0\}$, its image under $I$
with transported orientation, and the coordinate two-torus $E$
through the origin. The two curves meet the latter torus, so the
support is connected. Projection to $E$ has degree one on the
sum, whence its class $z$ is primitive. The product K\"ahler form
calibrates all three summands. Since inversion acts trivially on
second homology,
\[
 \A_I(z)=2g+\ell^2,\qquad
 B_z=2Q\oplus Q_E\oplus 0_2,\qquad
 b=2g+4=-\tr I_* ,
\]
where $Q_E$ is the standard unimodular alternating form.
Here $q=2$ since the first block vanishes modulo two.

For the second example set
\[
 T=J_g\times J_g\times(\R/\ell\Z)^{4g+2},
 \qquad I(x,y,t)=(y,x,-t).
\]
Sum the based curves in the two Jacobian factors through zero.
They are exchanged by $I$ and calibrated by the sum of the two
K\"ahler forms. The class is primitive since one integral pair
on the first factor evaluates to one. Now
\[
 \A_I(z)=2g,\qquad
 B_z=Q\oplus Q\oplus 0_{4g+2},\qquad
 b=4g+2=-\tr I_* .
\]
The rank is unchanged over every field. On anti-invariant
characters the two blocks contribute equally, so $q=0$.
The ambient dimension here is $2b-2$.

These representatives can be taken invariant as singular chains.
For two exchanged summands take a fundamental chain and its
pushforward. For an inverted square torus use a grid triangulation
preserved by inversion and barycentrically subdivide it, ordering
each simplex by face dimension. Inversion preserves the resulting
oriented fundamental chain. In both families the displayed areas
and the systole estimate give the claimed ratio.
\end{proof}

\section{Anti-invariant characters and fixed components}\label{sec:fixed}

The trace records the difference of two eigenspace dimensions.
To force fixed points on a representative we use odd degrees of
maps to the standard two-torus $\T^2=\R^2/\Z^2$. For equivariant
maps of manifolds see Browder \cite{Br} and Hanke and Puppe
\cite[\S 5]{HP}. A related rank occurs for a conformal involution
of a closed Riemann surface with $k>0$ fixed points. Gilman's
homology basis \cite[Proposition 1]{Gi} gives mod-two rank $k-2$
on reductions of anti-invariant integral one-classes. Each exchanged
pair of handles contributes an even pairing, and the remaining
$k-2$ generators carry a unimodular form.

We need to count distinct fixed components in the target.
The support of an integral current can even have dimension greater
than that of the current. We use local translations to read off
integer multiplicities near a fixed value.

\begin{lemma}\label{lem:parity}
Let $Z$ be an invariant closed integral two-current with support
$K$. Suppose $f\colon T\to\T^2$ is smooth, $fI=-f$, and
$f_\# Z=m[\T^2]$ for an odd integer $m$. Then
\[
 f(K\cap\Fix I)=\T^2[2],
\]
the set of the four points of order dividing two.
\end{lemma}

\begin{proof}
Fix $y\in\T^2[2]$ and suppose that $K\cap f^{-1}(y)$ contains
no fixed point. The fiber is nonempty since $m\ne0$. Cover it
by finitely many pairs
$P_i,I(P_i)$ of open patches with
$\overline{P_i}\cap I(\overline{P_i})=\varnothing$.
Deleting from each pair the union of the preceding pairs gives
disjoint Borel sets $E_i,I(E_i)$ with $E_i\subseteq P_i$ and
the same union $O$. Choose smooth functions $\phi_i$ odd under
$I$ and equal to one near $\overline{P_i}$, by subtracting the
$I$-pullback of a bump function supported off $I(\overline{P_i})$.
For small parameters
$a_i\in\R^2$ put
\[
 g_a=f+\sum_i\phi_i a_i\pmod{\Z^2}.
\]
Each $g_a$ is odd and homotopic to $f$. Since $Z$ is closed,
constancy \cite[Ch.~6, Theorem 2.41]{Si} and homotopy invariance
of integration of closed forms give $(g_a)_\# Z=m[\T^2]$.
By compactness, for all $a$ in a sufficiently small product of
balls, $g_a(K\setminus O)$ misses a fixed neighborhood of $y$.

Take smooth nonnegative approximate identities $\rho_j$ of integral
one centered at $y$, supported in that neighborhood and obtained
by rescaling a fixed radial bump. They are invariant under inversion.
Writing $dA$ for the standard area form, we have
\[
 m=2\sum_i F_{i,j}(a),\qquad
 F_{i,j}(a)=(Z\llcorner E_i)\big(g_a^*(\rho_j\,dA)\big).
\]
Indeed, $I$ interchanges each pair of restrictions and inversion
preserves orientation in dimension two.

For fixed $i$, freeze the other parameters and set $a_i=0$ to
obtain a map $h$. The Borel restriction preserves integer
rectifiability, irrespective of its boundary. Thus
$h_\#(Z\llcorner E_i)=\theta_i[\T^2]$ with a signed integer-valued
$L^1$ density by the area formula \cite[Ch.~6, Lemma 3.12]{Si}.
Since $g_a=h+a_i$ near $E_i$,
\[
 F_{i,j}(a)=\int_{\T^2}\theta_i(t)\rho_j(t+a_i)\,dA(t).
\]
By Lebesgue differentiation this tends to $\theta_i(y-a_i)$ for
almost every $a_i$. For each $j$ the integral defining $F_{i,j}$
is continuous in all parameters, so convergence to an integer is
a Borel condition. Fubini's theorem gives a single $a$ for which
every summand tends to an integer. This makes $m$ even, a
contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
For the support bound take any invariant closed integral
two-current $Z$ representing $z$. Put $K=\spt Z$ and suppose
$q>0$.
Write $I(x)=Ax+a$ in torus coordinates. For an integral
anti-invariant character $u\colon T\to\R/\Z$, choose $c_u$ with
$2c_u=u(a)$. Then $u-c_u$ is odd under $I$, regardless of the
existence of fixed points. For two such characters the degree of
$(u-c_u,v-c_v)$ on $Z$ equals $\pair{u\smile v}{z}$ by
\eqref{eq:pairing}. Some pair has odd degree because $q>0$.
Lemma~\ref{lem:parity} therefore gives a fixed point in $K$.

Distinct components of $\Fix I$ have distance at least
$\lambda/2$. Indeed a shorter minimizing segment between fixed
points is unique and hence fixed pointwise. Choose one point
$x_i$ in $K$ on each of the finitely many components met,
$i=1,\ldots,m$. Normalize every $u$ now by $c_u=u(x_1)$.
On each fixed component $u-c_u$ has a constant value in
$\{0,1/2\}$, identified additively with $\F$. This gives a linear
map
\[
 U\longrightarrow\F^m,\qquad
 \bar u\longmapsto (u(x_i)-u(x_1))_{i=1}^m .
\]
Indeed $L^-$ is saturated as the kernel of a homomorphism between
free abelian groups, so lifts of $\bar u$ differ by twice an
anti-invariant character.

Choose a $q$-dimensional complement of the radical of the restricted
pairing in $U$. Every nonzero element of this complement pairs
to one with some element of $U$. Lemma~\ref{lem:parity} gives all
four joint values for the corresponding normalized pair.
In particular every nonzero element of the complement has at
least two labels equal to one. Deleting the first coordinate,
which is always zero, and any one other coordinate therefore leaves
an injection of the complement into $\F^{m-2}$. Hence $m\ge q+2$.

For the area estimate take $Z$ to be an invariant minimizer as in
Lemma~\ref{lem:mass}. If $q=0$, apply \eqref{eq:density} at any
point of its support and let the radius tend to $\lambda/2$.
Otherwise $q\ge2$ since the pairing is alternating. Choose the
$x_i$ on the support of this minimizer as above.
The open balls of radius $\lambda/4$ about them are disjoint,
so \eqref{eq:density} gives
\[
 \A_I(z)\ge\Mass(Z)\ge m\pi\lambda^2/16
                       \ge(q+2)\pi\lambda^2/16 .
\]
Compare the packing of disks about Weierstrass points by Katz
and Sabourau \cite[p.~1192, proof of Proposition 3.6]{KaS},
\cite[Proposition 4.1]{KaSC}. Here the parity argument supplies
separated points on a possibly singular support in the ambient torus.

For sharpness take a holomorphic double cover $C$ of the sphere
branched at $2g+2$ distinct points, with $g\ge1$ and deck involution
$\iota$. Base the Abel--Jacobi embedding $j$ at a ramification
point $p$. Since the fibers $x+\iota x$ and $2p$ are linearly
equivalent, $j\iota=-j$ \cite[Proposition 2.3 and Theorem 2.5]{Mi}.
Take inversion on the product $J(C)\times E$ with $E$ a flat
two-torus. Since $\iota$ preserves orientation, the calibrated
current of $j(C)\times\{0\}$ is invariant. Its pairing is
$Q\oplus0_2$ with $Q$ unimodular, so $q=2g$ and $b=2g+2=-\tr I_*$.
By injectivity the fixed points on the support are exactly the
images of the $2g+2$ ramification points. Each is an isolated
fixed point of the ambient involution. Choose a smooth
$\iota$-equivariant triangulation of $C$ by Illman's theorem
\cite{Ill}. As in \S\ref{sec:examples}, barycentric subdivision
and ordering by face dimension give an invariant fundamental
chain. Its pushforward by $(j,0)$ has the same support as the
calibrated current.
\end{proof}

\subsection{The dependence on ambient dimension}
The trace and the ambient dimension determine the dimension of
the positive eigenspace. Its dimension limits how much rank the
cup pairing can lose on restriction to $U$ if reduction modulo two
preserves rank. This last condition means that all the nonzero
elementary divisors of the alternating form in \eqref{eq:normal}
are odd. The exchanged Jacobians in \S\ref{sec:examples} satisfy it.
The next result gives the optimal order under these hypotheses.

\begin{corollary}\label{cor:dimension}
Let $b\ge4$ and $n\ge b$ be even. Among all flat $n$-tori,
isometric involutions of trace $-b$ on real first homology and
invariant integral two-classes of total real rank $b$ whose
degree-one rank is unchanged modulo two, one has
\begin{equation}\label{eq:dim}
 \inf\frac{\A_I(z)}{\lambda^2}
       \asymp\frac{b}{\log b}+(2b-n)_+ .
\end{equation}
The upper bound can be realized with primitive classes.
\end{corollary}

\begin{proof}
The positive eigenspace has dimension $p=(n-b)/2$. Since
$L^-$ is saturated, $U$ has codimension $p$ over $\F$.
Restriction to $U$ deletes $p$ rows and $p$ columns in an adapted
basis, so $q\ge b-2-2p=2b-n-2$. Combining \eqref{eq:rank} with \eqref{eq:fixed} gives the
lower bound in \eqref{eq:dim}.

For the converse write $r=(b-2)/2$, choose
$g=\lfloor\min(p,r)/2\rfloor$ and put $h=r-2g$. Normalize all
factors to systole one. Exchange two copies of $J_g$ carrying
the two based curves of \S\ref{sec:examples}, omitting them for
$g=0$. Invert $h$ square two-tori and include their fundamental
cycles. Add $p-2g$ circles with identity action and $p+2g+2$
circles with inversion, carrying no cycle. All summands lie in
coordinate factors through the origin.

The positive and negative eigenspace dimensions are $p$ and $p+b$.
The sum of the classes is primitive, with degree-one rank
$4g+2h=b-2$ over every field and $q=2h$. Its invariant representative
has area $2g/\ell_g^2+h$, with the first term omitted for $g=0$.
Since $x/\log(1+x)$ is increasing and $h\le(r-p)_++1$,
\eqref{eq:bs} bounds this area by
$C(b/\log b+(2b-n)_+)$.
\end{proof}

For instance, if $n\le(2-\eta)b$ for fixed $\eta>0$, the hypotheses
of Corollary~\ref{cor:dimension} imply \eqref{eq:proposal} with a
constant depending only on $\eta$. At $n=2b-2$ the exchanged
Jacobians of Theorem~\ref{thm:trace} already allow the full
logarithmic loss for $b=4g+2$.

\appendix
\section{The second term at rank two}\label{sec:ranktwo}

By \S\ref{sec:comparison}, $s_2=s_{2,k}$ for every $k\ge1$, and
both equal the least covolume $\Delta_2$ of a rank-two sublattice
of $\Lambda$. The following estimate shows that the order
of the error in \eqref{eq:minimal}, and in \eqref{eq:uniform}
at $R=1$, is sharp. The number of primitive rank-two sublattices
of bounded covolume has infinite second moment for $n\ge4$.
Kim \cite[Theorem 4 and its proof in \S 4]{Kim} observes that for
$n>4$ one can restore convergence by imposing a lower bound on
the length of a common primitive vector of two distinct planes.
We obtain a cutoff at the required scale by restricting the shapes
of the individual lattices.

\begin{theorem}\label{thm:ranktwo}
For Haar probability on $X_n$, put $A_*=\nu_n n^{-1/(2n)}$. Then
\[
 \E\left|\frac{s_2}{A_*}-1\right|=O(1/n),\qquad
 \frac{\E s_2}{\nu_n}=1-\frac{\log n}{2n}+O(1/n).
\]
\end{theorem}

\begin{proof}
Assume $n$ is sufficiently large. For an ordered independent pair
$U=[u,v]$ put
\[
 D=|u\wedge v|,\qquad x=\frac{\langle u,v\rangle}{|u|^2},
 \qquad y=\frac{D}{|u|^2}.
\]
The pushforward of Lebesgue measure $du\,dv$ is
\[
 \frac{n(n-1)}2\,\omega_n\omega_{n-1}\,
 D^{n-1}\,dD\,\frac{dx\,dy}{y^2}.
\]
Indeed, at $|u|=R$ the signed parallel component and perpendicular
length of $v$ are $Rx,Ry$, and $D=R^2y$. By \eqref{eq:rogers},
the mean number with $D\le A$ in a fixed region of finite positive
hyperbolic area is comparable to
\[
 n\omega_n\omega_{n-1} A^n\asymp
 \sqrt n\,(A/\nu_n)^n=(A/A_*)^n
\]
by Stirling's formula. Each planar lattice has a basis with
$|x|\le1/2$, $x^2+y^2\ge1$, by taking a shortest vector and
reducing a complementary vector along it. This region has finite
hyperbolic area, so $\Prob\{s_2\le A\}\le C(A/A_*)^n$.

Now restrict to $19A/20\le D\le A$ and a small closed disk about
$(1/2,\sqrt3/2)$ in the upper half-plane. At its center the form
\[
 |Uc|^2/D=(c_1+xc_2)^2/y+yc_2^2,\qquad c\in\Z^2,
\]
has minimum $2/\sqrt3$ on nonzero vectors. Fix the disk so small
that, for some $\eta>0$,
\[
 |Uc|\ge(1+\eta)\sqrt A\qquad(0\ne c\in\Z^2).
\]
This follows by uniform comparison of the forms with the central
one, since $19/(10\sqrt3)>1$. The mean count $\mu$ still
satisfies $\mu\asymp(A/A_*)^n$ since the shell retains the factor
$1-(19/20)^n$.

Let $X$ count just the pairs generating a primitive sublattice.
For index $h$ in the saturation, write the pair as $VB$ with
$V$ a basis of the saturation and $B$ an integral matrix in
row Hermite normal form. As in Lemma~\ref{lem:index}, at most
$h^4$ such matrices occur, each costing $h^{-n}$ in
\eqref{eq:rogers} when we count all independent $V$. Hence
$0\le\mu-\E X\le\mu\sum_{h\ge2}h^{4-n}=O(2^{-n}\mu)$.

In $\E X^2$ two pairs of combined rank four contribute at most
$\mu^2$ by \eqref{eq:rogers} after dropping primitivity. At rank
two they are bases of the same lattice. All allowed pairs have
both singular values comparable to $\sqrt A$ by the shape
restriction. The unimodular change of basis has bounded entries,
so there are $O(1)$ allowed bases in each lattice. The contribution
at rank two is $O(\mu)$.

At rank three the planes meet along a rational line. Let $w$
generate its lattice and put $L=|w|$. Since each sublattice is
saturated, $w$ belongs to both and is primitive in each. Hence $L\ge(1+\eta)\sqrt A$.
Complete $w$ to bases $w,z$ and $w,z'$ of these lattices, reducing
each companion along $w$ so that its parallel component has length
at most $L/2$. Each independent triple $w,z,z'$ so obtained
determines both lattices, hence accounts for $O(1)$ pairs of
allowed bases. Since $|w\wedge z|\le A$, the possible $z$ for
given $w$ lie in a cylinder of volume $L\omega_{n-1}(A/L)^{n-1}$,
and likewise for $z'$. Applying \eqref{eq:rogers} to all independent
triples in these regions bounds the contribution by
\[
 Cn\omega_n\omega_{n-1}^2 A^{2n-2}
 \int_{(1+\eta)\sqrt A}^\infty L^{3-n}\,dL
 \le Ce^{-cn}\omega_n\omega_{n-1}^2 A^{3n/2}.
\]
Dividing by $\mu^2$ gives at most $Ce^{-cn}/(n^2\omega_n A^{n/2})$.
For $A\ge A_*$ this is exponentially small, since
$\omega_n A_*^{n/2}\asymp n^{-3/4}$.

Consequently for $A\ge A_*$,
\[
 \Prob\{s_2>A\}\le\Prob\{X=0\}
 \le \frac{\operatorname{Var}X}{(\E X)^2}
 \le C\big((A_*/A)^n+e^{-cn}\big).
\]
Integrate the lower tail up to $A_*$ and the upper tail up to
$2A_*$. Their sum is $O(A_*/n)$. Above $2A_*$ use
$s_2\le\lambda_n^2$ and \eqref{eq:last}. The integral there is
exponentially small relative to $A_*$ since $\rho_n^2/A_*\to1$.
This proves the first assertion. Expanding $A_*/\nu_n$ gives
the second, and the reverse triangle inequality gives
$\E D_1=\E D_{1,k}=(\log n)/(2n)+O(1/n)$ for all $k\ge1$.
\end{proof}

\end{document}